\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{microtype}
\usepackage{enumitem,booktabs,longtable,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,pdfauthor={},pdftitle={Resolutions of conjectures on surface webs}]{hyperref}
\usepackage{geometry}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2.0em}
\setlist[itemize]{leftmargin=1.6em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathcal A}
\newcommand{\R}{\mathcal R}
\newcommand{\U}{\mathcal U}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Gr}{Gr}

\allowdisplaybreaks[2]
\title[Conjectures on surface webs]{Resolutions of conjectures on surface webs}
\date{November 22, 2026}
\begin{document}
\begin{abstract}
We prove the coefficient-localization, boundary-direction, and boundary-color
conjectures for the native $\SL_3$ web cluster structures on bordered surfaces.
We also give a six-flag biweb with a tree representation which is not a cluster
monomial, disproving the forest implication in the biweb conjecture.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

The tensor-diagram construction of \cite{FPdisk,FPsurface} attaches cluster
structures to rings of invariants of vectors, covectors, and unimodular
matrices.  Its extension from a disk to a bordered surface introduces two
features.  Closed curves give trace invariants, and a boundary proxy may pass
around a boundary component before its defining caterpillar terminates.
Consequently the ordinary invariant ring and the cluster algebra need not be
identified by the disk argument alone.

We work with the native vector--covector decorations of \cite{FPsurface}.
In particular, a black marked point carries one vector and a white marked
point carries one covector.  Affine-flag decorations occur only in the last
part of the paper.  Let $S$ be a connected oriented surface of genus $g$ with
$h>0$ boundary components and no punctures.  Every boundary has marked points,
and its cyclic black--white word is nonalternating.  Write $a,b$ for the
numbers of white and black points and $c=2g+h-1$.  With $V=\C^3$ endowed with
a volume form, put
\[
 \R(S)=\C[(V^*)^a\times V^b\times\SL(V)^c]^{\SL(V)}.
\]
Let $\A(S)$ and $\U(S)$ denote the cluster and upper cluster algebras of
\cite{FPsurface}.  Original coefficient variables are not inverted in
$\A(S)$.  Let $\mathcal D$ be the multiplicative set they generate.
The small polynomial disk cases are described in Section~\ref{pre-small}.

\begin{theorem}[Coefficient localization]\label{main-localization}
For every such surface in the native tensor-diagram construction,
\[
 \A(S)[\mathcal D^{-1}]
   =\R(S)[\mathcal D^{-1}]
   =\U(S)[\mathcal D^{-1}].
\]
Thus Conjecture~17 of \cite{FPsurface} holds.
\end{theorem}

\begin{theorem}[Boundary directions]\label{main-directions}
Reverse the direction used to construct special-invariant proxies on any
chosen subset of boundary components.  The resulting cluster structure is
the same structure in the same invariant field, with the same actual
coefficient functions.  Thus Conjecture~24 of \cite{FPsurface} holds.
\end{theorem}

\begin{theorem}[Boundary colors]\label{main-colors}
Complement all colors on each boundary component in any chosen subset.
The mutable exchange quivers before and after this change belong to the
same mutation class.  Thus Conjecture~25 of \cite{FPsurface} holds.
\end{theorem}

The two invariance assertions have different meanings.  The direction
assertion identifies actual cluster functions and their compatibility.
The color assertion concerns the mutation class of the mutable quiver; the
two native invariant fields can have different numbers of vector and
covector arguments.

The coefficient-localization proof uses explicit frames whose determinants
are products of original coefficients.  For several boundary components,
cross-boundary arcs recover holonomy matrices.  On one boundary, root
derivations and finite principal-open covers recover the missing columns.
The one-mark case requires a separate argument: two boundary proxies recover
all matrix entries up to the two boundary traces, and valuation theory followed
by a finite cover recovers those traces.  The second proxy is supplied by the
direction theorem.  The proof of that theorem is independent of localization;
there is no circular use of Theorem~\ref{main-localization}.

Our final result concerns the bivariant, affine-flag version of the
construction.

\begin{theorem}[A forest counterexample]\label{main-forest}
In the $\SL_3$ Fock--Goncharov cluster algebra of a disk with six affine
flags, there is a non-elliptic single biweb invariant which has a connected
tree tensor representation but is not a cluster monomial.  It is not even
a frozen Laurent monomial times a cluster monomial.  Consequently the
forest-to-cluster-monomial implication in the second clause of Conjecture~28
of \cite{FPsurface} is false.
\end{theorem}

The construction in Theorem~\ref{main-forest} comes from the diagrammatic
phenomenon already displayed in \cite[Section~10, Figure~26]{FPdisk}.
That example establishes that decomposable web invariants with a tree
representation need not be cluster monomials.  Here we place the diagram
in the six-flag space, verify the additional biweb conditions and the flag
relations, and use the actual quasi-isomorphism of \cite[Theorem~7.2]{Fraser}
to exclude all frozen Laurent multiples of cluster monomials.  The elementary
prime-factor argument is given in full.  The example is decomposable; it
does not contradict a conjecture with an additional indecomposability
hypothesis.  No conclusion about the other clauses of Conjecture~28 is
needed.

We first recall the tensor and seed conventions.  The boundary symmetries
are proved before coefficient localization.  We then treat the ordinary
boundary configurations, the one-mark case, and the upper-cluster-algebra
comparison.  The final section and its appendix give the explicit six-flag
counterexample and a finite tensor-contraction certificate.
\section{Tensor and cluster preliminaries}\label{pre-section}

\subsection{Cross products and transport}
The volume form defines alternating maps
\[
 V\times V\longrightarrow V^*,\quad (u,v)\longmapsto u\times v,
 \qquad
 V^*\times V^*\longrightarrow V,\quad (\alpha,\beta)\longmapsto\alpha\times\beta.
\]
Our convention is $(u\times v)(w)=\det(u,v,w)$ and its dual.  For example,
\begin{align}
 \alpha\times(u\times v)&=\alpha(v)u-\alpha(u)v,\label{pre-cross1}\\
 (u\times v)\times(w\times z)
   &=\det(u,v,z)w-\det(u,v,w)z.\label{pre-cross2}
\end{align}
All tensor identities below follow from these formulas and multilinearity.
An element $G\in\SL(V)$ transports vectors by $u\mapsto Gu$ and covectors
by $\alpha\mapsto\alpha G^{-1}$.  Thus cross products commute with transport.
At a cut crossed in the opposite direction we use $G^{-1}$.

Choose a lift of each boundary interval.  If its period is $m$ and boundary
holonomy is $H$, write
\[
 u_{i+m}=Hu_i,\qquad \alpha_{i+m}=\alpha_iH^{-1}.
\]
The native vector is $u_i$ at a black point and the native covector is
$\alpha_i$ at a white point.  The other half is the proxy.  With the
forward boundary convention the recursion is
\begin{equation}\label{pre-proxy}
 \alpha_i=u_i\times u_{i+1}\quad(i\text{ black}),\qquad
 u_i=\alpha_i\times\alpha_{i+1}\quad(i\text{ white}).
\end{equation}
The recursion stops at the first adjacent pair of equal colors.  This is
precisely why nonalternation is assumed.  Products across a cut are transported
before they are taken.  In particular $\alpha_i(u_i)=0$.

A special bipod along a simple arc is the pairing of the transported proxies
at its endpoints.  A special tripod is the determinant of the three proxies
at the corners of a contractible triangle.  Corners can be different lifts
of the same marked point.  Their cyclic order is the order in that actual
triangle, not an arbitrary ordering of group words.  A tensor diagram can
have crossings; a web has none.  Non-ellipticity excludes a contractible
loop, an internal digon, and an internal four-cycle.  Splitting a boundary
clasp means separating its incident half-edges into different leaves.

\subsection{Published structural inputs}\label{pre-inputs}
We use the following precise parts of the native construction
\cite[Propositions~6--14 and Theorems~15--19]{FPsurface}, with the disk
factorization rules of \cite[Sections~6--8]{FPdisk}.

For a triangulation $T$, form $K(T)$ from the two directed bipods on each
edge and the vector tripod in each triangle.  Factor its nonzero elements
into indecomposable special invariants.  The set of factors, without
repetitions, is an extended cluster $\mathbf z(T)$ in $\Frac\R(S)$.
Indecomposable special invariants are irreducible elements of $\R(S)$.
The distilled three-term skein identities give the actual exchange
relations.  In particular, the one-step exchange partners of this seed are
also indecomposable special invariants.  Triangulation seeds are mutation
equivalent, $\A(S)\subset\R(S)$, and every invariant is Laurent in every
extended cluster.  For a nondisk surface,
\begin{equation}\label{pre-cardinality}
 |\mathbf z(T)|=3(a+b)+8(c-1),\qquad
 |\mathbf d|=a+b,
\end{equation}
where $\mathbf d$ is the set of original coefficient functions.  On disks
the exceptional coefficient lists are retained.

Deleting a marked point gives the natural injection of invariant rings;
replacing a same-colored adjacent pair by its cross product gives another
injection.  If both signatures remain admissible, each injection realizes
the smaller native cluster structure by freezing some mutable vertices and
deleting vertices with zero columns to the remaining mutable set.  The
actual functions, and not just the quivers, are part of these statements.
Section~\ref{sym-sec-direction} explains the descent argument we will use for
such substructures.

We also use that $\R(S)$ is a unique factorization domain with unit group
$\C^*$, as in the proof of \cite[Theorem~15]{FPsurface}; see
\cite[Theorem~3.17]{PopovVinberg}.  It is a finitely generated normal domain.
The invariant generators consist of traces of matrix words, pairings of
transported vectors and covectors, and determinants of three transported
vectors or covectors \cite[Theorem~1]{FPsurface}.  Thus a frame with
invertible determinant, all native coordinates in that frame, and all
generating holonomy matrices in that frame generate the localized invariant
ring.  This last observation is simply substitution into the displayed
generators, and does not require any identification of a skein algebra with
an invariant ring.

For clarity, when passing to invariant frames we use the following
elementary form of this observation.  If $F=(f_1,f_2,f_3)$ is an equivariant
matrix with invariant unit $\delta=\det F$, then
$G=F\diag(1,1,\delta^{-1})$ lies in $\SL_3$.  Sending a configuration to
$G$ and to its transform by $G^{-1}$ gives an isomorphism of its frame-open
set with $\SL_3\times Y$, where $Y$ is the slice with normalized frame.
The inverse sends $(G,y)$ to $G\cdot y$.  Both maps are regular because
$\delta$ is inverted.  Taking invariants therefore gives $\C[Y]$.

\subsection{Laurent conventions}
For a seed $t$ let $\mathbf x_t$ be its mutable cluster.  Set
\[
 L_t=\C[\mathbf d^{\pm1},\mathbf x_t^{\pm1}],\qquad
 \U_{\mathcal D}=\bigcap_t L_t
       \ \subset\ \Frac\R(S).
\]
This notation places all original coefficients in the coefficient torus
before taking the intersection.  We will prove equality with
$\R(S)[\mathcal D^{-1}]$ directly.  The sandwich
\begin{equation}\label{pre-upper-sandwich}
 \A(S)[\mathcal D^{-1}]
 \subseteq\U(S)[\mathcal D^{-1}]
 \subseteq\U_{\mathcal D}
\end{equation}
is valid for either of the usual polynomial or Laurent original-coefficient
conventions for $\U(S)$.  We never interchange localization with an
infinite intersection without this argument.

A cluster monomial in this paper has nonnegative integer exponents in an
extended cluster.  A \emph{localized} cluster monomial can in addition have
negative exponents in variables explicitly designated as inverted.  These
two notions will be distinguished in the root-derivation argument and in
the six-flag counterexample.

\subsection{The elementary small disks}\label{pre-small}
The general triangulation count is not used on disks with at most four
marked points.  Their invariant rings are polynomial rings, with the
elementary generators regarded as coefficients.  With three monochromatic
points the generator is their determinant; with a mixed nonalternating
triple the generators are its two vector--covector pairings.  With four
points the generators are the four triple determinants in the monochromatic
case, the three pairings and one determinant in the $(1,3)$ or $(3,1)$ case,
and the four pairings in the $(2,2)$ case.  They are algebraically independent:
in the determinant cases choose three inputs as a frame, and in the pairing
cases choose the independent inputs first and solve for the other ones.
For at most two admissibly colored points the ring is $\C$.
These descriptions also follow immediately from the elementary invariant
generators.  Their mutable quivers are empty, direction reversal leaves the
listed functions unchanged, and color complementation dualizes the list.
All three assertions of the paper are immediate in these degenerate cases.
For the five-point alternating-tail disk, we keep the six coefficients of
\cite[Remark~6.8]{FPdisk}, instead of the generic five-coefficient count.
\section{Reversing boundary directions}\label{sym-sec-direction}

The direction used to construct a proxy is separate from the orientation of
the surface.  In particular, changing that direction does not reflect a
volume tensor.  We prove the following assertion with this convention.

\begin{theorem}\label{sym-direction}
Reversing the proxy construction direction on any collection of boundary
components leaves the Fomin--Pylyavskyy cluster structure unchanged, as a
cluster structure in the same invariant field with the same coefficient
functions.
\end{theorem}

We first give a descent argument.  It will also be used for changes of color.

\subsection{Freezing and deletion}

A substructure obtained by \emph{freezing and deletion} has the precise
meaning of \cite[Definition 8.7]{FPdisk}: in an ambient seed, freeze some
mutable vertices and then delete vertices not adjacent to any remaining
mutable vertex.  The retained variables are the original rational functions.
No deleted function is specialized to a number.

\begin{lemma}\label{sym-descent}
Suppose that two such substructures of one ambient cluster structure have
the same embedded fraction field and the same final frozen variables.
Then they have the same extended variables and the same clusters.  Their
exchange data agree in the sense of the cluster-structure convention of
\cite[Definition 7.10]{FPdisk}.
\end{lemma}

\begin{proof}
Choose an ambient seed presenting the second substructure.  Let $I$ be its
retained mutable indices, $J$ all the other ambient mutable indices, $E$
the deleted extended coordinates, and $Z$ the retained extended
coordinates.  The defining condition is
\begin{equation}\label{sym-zero-block}
 b_{ei}=0\qquad(e\in E,\ i\in I).
\end{equation}
The matrix mutation formula shows that this condition persists under
mutations in $I$.  Such mutations are therefore precisely the ambient
mutations with the deleted coordinates omitted.  In particular the
embedded field of the second substructure is $K=\C(Z)$.

If an ambient cluster variable $x$ belongs to $K$, its Laurent expansion in
the presenting ambient seed is independent of $E$.  Indeed,
\[
 \C[Z^{\pm1},E^{\pm1}]\cap\C(Z)=\C[Z^{\pm1}],
\]
by the linear independence of Laurent monomials in the algebraically
independent coordinates $E$.  Its denominator coordinate at each deleted
ambient mutable variable is thus zero.  The denominator criterion
\cite[Theorem 6.3]{CaoLi} implies that $x$ is compatible with each such
variable.  The possibility that $x$ is itself a deleted variable is
excluded by algebraic independence.

Now take an extended variable $x$ of the first substructure.  If it is
ambient frozen, the same field argument shows that it is retained in the
second substructure.  If it is ambient mutable, it is compatible with
every retained member of $J$: these are among the common final frozen
variables and occur together with $x$ in an ambient lift of a cluster of
the first substructure.  It is compatible with the deleted members of
$J$ by the preceding paragraph.  A finite pairwise compatible collection
of cluster variables lies in a cluster, by \cite[Theorem 7.4]{CaoLi}.
Moreover, clusters containing a fixed collection are connected by
mutations retaining that collection, by \cite[Theorem 6.2]{CaoLi}.
Apply these statements to $x\cup J$.  A path retaining $J$ uses only $I$;
by \eqref{sym-zero-block} it descends to the second substructure.  Hence
$x$ belongs to that substructure.  Interchanging the two structures gives
equality of their extended variable sets.

The same argument works with any finite set $S$ compatible in the first
substructure.  Its ambient lift is compatible, and every member of $S$
is compatible with $J$.  The two results just quoted place $S\cup J$ in
an ambient cluster and connect it to the presenting cluster while
retaining $J$.  Thus $S$ is compatible in the second substructure.
The converse follows on interchanging the two.  Maximal compatible sets,
with the common frozen variables adjoined, are consequently the same
extended clusters.

The exchange partner is determined by the adjacent clusters.  Its product
with the old variable has a unique expression as the sum of the two
exchange monomials in the common algebraically independent extended
cluster.  This determines each exchange column up to sign; skew symmetry
makes the choices consistent on each connected mutable component.  These
are exactly the component reversals allowed in the cited convention.
\end{proof}

When an exact comparison of matrices is needed, we use the following
strengthening.  Choose a common retained extended cluster $Z$ and ambient
seeds realizing it in the two substructures.  The fixed-face connectivity
theorem connects these ambient seeds while retaining every ambient mutable
member of $Z$.  Every mutation on this path is at a deleted vertex.
Initially, every such vertex has zero adjacency to every retained mutable
vertex.  The zero block persists along this path as well, since mutation
at a vertex of a zero block cannot create an entry across that block.
The entries between retained mutable vertices, and their entries with
retained frozen vertices, are unchanged.  Thus the induced source
matrices agree in the inherited ambient conventions.  This observation
will prevent an unwarranted identification of a quiver with its negative.

\subsection{The coefficient set and a fixed fork embedding}

On a boundary lift, let $U_i\in V$ and $\alpha_i\in V^*$ denote the two
completed proxies.  At a black point $U_i$ is native, and at a white point
$\alpha_i$ is native.  The cross products are normalized by
$(u\times v)(w)=\det(u,v,w)$ and its dual.  Native and proxy tensors are
transported by the actual surface holonomies.

\begin{lemma}\label{sym-coefficients}
The set of original coefficient functions on a boundary is unchanged by
reversing its proxy direction.
\end{lemma}

\begin{proof}
For an opposite-color boundary edge the nonzero coefficient is the native
vector--covector pairing, which is unchanged.  Let $i$ be a same-color
edge and let $j>i$ be the next same-color edge on the universal cover.
The coefficient associated with $i$ in the forward convention is the
unrooted caterpillar with end forks at $(i,i+1)$ and $(j,j+1)$ and with
the intervening alternating native leaves.  Reading this same tree from
the other end is the coefficient associated with $j$ in the reverse
convention.  Its evaluation is unchanged: re-rooting reassociates
contractions, and the elementary reassociation
\[
 \gamma(\alpha\times\beta)
 =\det(\gamma,\alpha,\beta)
 =\beta(\gamma\times\alpha)
\]
is cyclic and has positive sign.  The vector version is identical.

If there is only one same-color edge in a period, its next occurrence is
its holonomy translate.  Transport the whole tree back by that holonomy;
its determinant is one, so the evaluations are still exactly equal.
For a single black mark this is the identity
\[
 \det(v,Hv,H^2v)=\det(H^{-1}v,v,Hv).
\]
The dual identity handles a white mark.  The coefficient definition in
\cite[Proposition 9]{FPsurface}, or its factor-set version in the exceptional
disk cases, gives precisely these functions and their indecomposable
factors.  Equality of the unrooted functions and uniqueness of their
normalized special factorization also gives equality of the factor sets.
\end{proof}

Replace every white point by two adjacent black points through the
\emph{fixed} physical substitution $\alpha=a\times b$.  The cyclic order
of the fork is that of the oriented surface.  Reversing the proxy search
direction does not change this substitution or its sign.  The map on
configuration spaces is surjective: every covector is a cross product of
two vectors, including zero.  Its pullback $\Phi$ is therefore injective.
The functoriality theorems \cite[Theorems 18--19]{FPsurface} realize both
source direction choices by freezing and deletion through this same
$\Phi$.  The operations compose, since the zero block
\eqref{sym-zero-block} persists.  The fraction-field assertion of
\cite[Theorem 15]{FPsurface} gives their common embedded field
$\Phi(\Frac\R)$; Lemma~\ref{sym-coefficients} gives their common final
frozen set.  Consequently, once the all-black direction assertion is
proved in a given topology, Lemma~\ref{sym-descent} proves it for all
admissible signatures in that topology.  No equality $\A=\R$ or
$\A=\U$ is used here.

\subsection{A collar based on another boundary}

Suppose that there are at least two boundary components and all marks
are black.  Choose a marked point $q$ on a component different from the
one being changed.  A thin neighborhood of the selected boundary and a
simple stem from $q$ gives a collar with a single seam based at $q$.
Its fan triangles, in the universal cover, are
\[
 (u,v_i,v_{i+1})\quad(1\leq i\leq m),
 \qquad (u,Hv_1,Hu),\qquad v_{i+m}=Hv_i.
\]
Here $u$ is the native vector at $q$, $H$ is the selected boundary
holonomy, and $\beta$ is the actual unchanged covector proxy at $q$.
The last triangle closes the collar.  Its two incidences at $q$ are
distinct lifted corners.  Introduce
\begin{align*}
 A_i&=\det(u,v_i,v_{i+1}) &&(0\leq i\leq m+1),&
 B_i&=\beta(v_i) &&(1\leq i\leq m+1),\\
 d_i&=\det(v_i,v_{i+1},v_{i+2}) &&(1\leq i\leq m),&
 C_0&=\det(u,Hv_1,Hu),\\
 E&=\beta(Hu),&&& F&=(H\beta)(u).
\end{align*}
The $d_i$ are the original coefficients on the selected boundary.  The
forward fan has $A_1,\ldots,A_{m+1}$, whereas the backward fan has
$A_0,\ldots,A_m$.  All the other displayed functions are common.
Indeed, a spoke contributes its proxy pairing, while the boundary
triangle determinant contributes $A_i$ in both conventions.

Set $u_0=H^{-1}u$ and $v_0=H^{-1}v_m$.  The five-vector determinant
relation, with the common vector $v_1$, gives
\begin{equation}\label{sym-collar-exchange}
 A_{m+1}A_0=A_1A_m+d_mC_0.
\end{equation}
For example, the five factors other than $A_1$ can be written
\[
 A_{m+1}=\det(u_0,v_1,v_2),\quad
 A_0=\det(u,v_0,v_1),\quad A_m=\det(u_0,v_0,v_1),
\]
\[
 d_m=\det(v_0,v_1,v_2),\qquad C_0=\det(v_1,u,u_0).
\]
These identities also prove \eqref{sym-collar-exchange} when $m=1$,
where its first term on the right is $A_1^2$.

We record the entire matrix calculation to identify this relation as an
actual seed mutation.  The seven slots of an $\SL_3$ triangle are
$210,120,201,102,021,012,111$.  We may include its three side arrows:
they cancel on internal edges and vanish at the zero boundary slot.
The two boundary-triangle tables are
\[
\begin{array}{c|rrrrrrr}
 &210&120&201&102&021&012&111\\ \hline
 +&B_i&A_i&B_{i+1}&A_{i+1}&0&d_i&A_i\\
 -&B_i&A_{i-1}&B_{i+1}&A_i&d_{i-1}&0&A_i
\end{array}
\qquad(d_0=d_m).
\]
These are exactly the exposed triangle blocks of
\cite[Figures 8--9]{FPsurface}.  Their arrows after deletion and
identification are, respectively,
\begin{align}
 &B_i\to B_{i+1},\quad B_{i+1}\to A_i,\quad A_i\to A_{i+1},
 \quad A_{i+1}\to B_{i+1},\quad A_{i+1}\to d_i\to A_i;
 \label{sym-collar-plus}\\
 &B_i\to B_{i+1},\quad B_i\to A_{i-1},\quad A_{i-1}\to A_i,
 \quad A_i\to B_i,\quad A_i\to d_{i-1}\to A_{i-1}.
 \label{sym-collar-minus}
\end{align}
The closing triangle has tables
\[
\begin{array}{c|rrrrrrr}
 &210&120&201&102&021&012&111\\ \hline
 +&B_{m+1}&A_{m+1}&E&F&A_1&B_1&C_0\\
 -&B_{m+1}&A_m&E&F&A_0&B_1&C_0.
\end{array}
\]
Its forward arrows are
\begin{gather*}
 B_{m+1}\to E,\quad
 B_{m+1}\to A_{m+1}\to C_0\to B_{m+1},\quad
 E\to C_0\to F\to E,\\
 A_1\to A_{m+1},\quad C_0\to A_1\to B_1\to C_0,
 \quad F\to B_1.
\end{gather*}
The backward list replaces $A_{m+1},A_1$ by $A_m,A_0$.
On summing the forward blocks, the column at $A_{m+1}$ is exactly
\begin{equation}\label{sym-collar-column}
 A_1,A_m\longrightarrow A_{m+1}\longrightarrow d_m,C_0.
\end{equation}
Mutation reverses these arrows and adds
$A_1\to d_m$, $A_1\to C_0$, $A_m\to d_m$, and $A_m\to C_0$.
The middle two appropriate arrows cancel $C_0\to A_1$ and
$d_m\to A_m$.  Comparing \eqref{sym-collar-plus} and
\eqref{sym-collar-minus} after shifting the index shows that all
interior terms agree; the surviving additions are precisely the two end
changes.  The closing block supplies the changes at $B_1,B_{m+1}$.
Thus mutation at $A_{m+1}$ gives the whole backward matrix and replaces
that function by $A_0$ according to \eqref{sym-collar-exchange}.
For $m=1$ the repeated incoming vertex gives multiplicity two; one copy
of each relevant added arrow cancels and the other remains.

Here the functions really are the factors in the original seed.
Choose the fundamental-group generators to include $H$ and omit the
anchor boundary generator.  Then $H$ is an independent $\SL_3$ matrix.
For $m\geq2$ each $A_i$ is a three-vector determinant after an invertible
change of a native vector by $H$.  For $m=1$ it is linear in $u$, with
coefficient vector $H^iv\times H^{i+1}v$.  For $v\ne0$ the vanishing
of this coefficient imposes the two conditions $Hv\in\langle v\rangle$;
the locus $v=0$ has codimension three.  Thus the coefficients have no
common divisor and the linear polynomial is irreducible.  The same
argument applies to $C_0$, linear in $v_1$ with coefficient obtained
from $u\times H^{-1}u$ by an invertible transport.  Finally $B_i$ is
linear in its target native vector.  The zero locus of its coefficient
$\beta$ has codimension at least two, both when $\beta=u\times w$
for distinct native vectors and when $\beta=u\times Ku$ for a
one-point anchor.  In the latter case $K$ is an invertible change of
the free $H$ coordinate, with all other group coordinates fixed.
This proves the needed primitivity of these functions.

\begin{lemma}\label{sym-collar-factor-list}
The displayed collar factor list has no further identifications, apart
from the annulus folds in \eqref{sym-annulus-folds}.  The same assertion
holds if the exterior has arbitrary colors and the black anchor is
chosen in a same-color adjacent pair, or is its boundary's only mark.
\end{lemma}
\begin{proof}
Such an anchor still has the form $\beta=u\times w$ with an independent
native neighbor, or the corresponding ordered cross product of $u$ and
$Ku$ at a one-mark boundary.  The preceding primitivity proof is
unchanged.  We check distinctness of the positive-target-degree factors.
The original target coefficients $d_i$ have anchor degree zero, whereas
$A_i,B_i,C_0$ have positive anchor degree.  The pairwise distinctness of
the $d_i$ is already part of the original coefficient-set theorem.  The $A_i$ have
total target degree two, whereas $B_i,C_0$ have target degree one.
Different physical target natives distinguish all the $B_i$, except
the two end spokes $B_1,B_{m+1}$.  For $m\ge3$, the unordered pair of
target natives similarly distinguishes the $A_i$ except $A_1,A_{m+1}$.

The remaining comparisons can be made on the legal family
$H=\diag(\lambda_1,\lambda_2,\lambda_3)$ with
$\lambda_1\lambda_2\lambda_3=1$.  Since
$A_{m+1}=\det(H^{-1}u,v_1,v_2)$, its coefficient of a fixed coordinate
monomial involving $u_j$ is $\lambda_j^{-1}$ times the corresponding
coefficient of $A_1$.  These are different nonconstant characters of
the diagonal torus.  When $m=2$, take
$u=e_1,v_1=e_2,v_2=e_3$; the three values are
\[
 A_1=1,\qquad A_2=-\lambda_2,\qquad A_3=\lambda_1^{-1},
\]
so no two are constant associates.  When $m=1$, the coefficient
vectors of $A_1,A_2$ as linear functions of $u$ are
$v\times Hv$ and $H^{-T}(v\times Hv)$.  For generic $v$ all three
coordinates of the first are nonzero, and the second multiplies them
by the distinct characters $\lambda_j^{-1}$.  They cannot be constant
associates either.  The backward list has the same argument after
shifting the lifted indices.

For the two end $B$ spokes the coefficient covectors are $\beta$ and
$H^T\beta$.  On the diagonal family, choose the anchor data so that
all three components of $\beta$ are nonzero.  With an independent
neighbor this is a generic choice of $u,w$.  With a one-point anchor
it is a generic choice of $u$ and diagonal $K$; even in the annulus
$K=H^{\pm1}$ gives this property.  The three coefficients are
multiplied by $\lambda_1,\lambda_2,\lambda_3$, excluding a constant
association.

Only $B_1,B_{m+1}$ can have the same target multidegree as $C_0$.
If the anchor has an independent neighbor $w$, the $B$ spokes have
positive $w$-degree and $C_0$ has none.  If the anchor has one mark
and the surface is not an annulus, its boundary holonomy can be
varied while fixing $H$ on a legal diagonal family.  For three or
more boundaries, vary another free boundary generator.  For two
boundaries and positive genus, keep all but one handle trivial and
vary its commutator.  Taking a diagonal handle matrix $A$ and a
cyclic permutation matrix $P\in\SL_3$, the commutators $[A,P]$
range over the diagonal torus: the three diagonal ratios can be
prescribed with product one, and a common scalar adjusts
$\det A$ to one.  The boundary relation therefore lets $K$ range
over that torus while $H$ stays fixed.  The covector $\beta$ then
varies nontrivially, whereas $C_0=\det(u,Hv_1,Hu)$ is unchanged.
Thus neither $B$ spoke can be a constant associate of $C_0$.
For the annulus, direct substitution gives exactly the two folds
in \eqref{sym-annulus-folds}; the end-spoke comparison just made
excludes any additional one.

Finally every exterior factor has target native degree zero and so
cannot equal any factor just considered.  This remains true for a
mixed exterior.  Factorization of an exterior function cannot acquire
a factor with positive target native degree, since that grading is
nonnegative.  Its actual exterior factor list is consequently
unchanged when only the selected boundary is recolored.
\end{proof}

The seam variables $E,F$ have zero entry in
\eqref{sym-collar-column}; an arbitrary exterior therefore attaches
without affecting the mutation.  This remains true under exterior
distillation.  Explicitly, if an interface special $p_j$ factors as
$\prod_a z_a^{L_{aj}}$, the exponent-difference rows of its exchange
monomials are multiplied by $L$.  Each such row is zero in the mutated
column, so this operation commutes with the mutation.  The exterior
factor list has target-boundary degree zero, while all factors in
\eqref{sym-collar-exchange} have positive target-boundary degree.
There is consequently no hidden identification with the mutated variable.

The two degenerations when the whole surface is an annulus with only
one mark on the anchor boundary deserve mention.  They are
\begin{equation}\label{sym-annulus-folds}
 \begin{array}{c|cc}
 \beta=u\times H^{-1}u&F=0&C_0=B_1\\
 \beta=Hu\times u&E=0&C_0=B_{m+1}.
 \end{array}
\end{equation}
The indicated zero vertex has no adjacency to $A_{m+1}$.  Among the two
vertices being merged, only $C_0$ has nonzero net adjacency to that
vertex.  Hence the positive-part mutation formula commutes with both
folds.  These cover both choices of the anchor direction.  We have
proved the all-black assertion for at least two boundary components,
and may repeat the argument one selected component at a time.

\subsection{One boundary and positive genus}

An exterior anchor is unavailable in this case.  Instead we change the
fan in the link of every marked point, using the actual lifted corners.
At a lift $v$ of a marked point list its link neighbors in order as
$u_0,\ldots,u_r$.  Define
\[
 [i,j]=\det(v,u_j,u_i),\quad
 x_j=[j,r],\quad y_j=[0,j],\quad
 T_j=[j-1,j],\quad d=[0,r].
\]
The endpoints satisfy
\[
 x_0=d,\quad x_{r-1}=T_r,\quad x_r=0,
 \qquad y_0=0,\quad y_1=T_1,\quad y_r=d.
\]
The forward proxy gives $x_1,\ldots,x_{r-2}$; the reverse proxy gives
$y_2,\ldots,y_{r-1}$.  In a one-mark component the two endpoint
neighbors are $H^{-1}v,Hv$, where $H$ is the actual product of handle
commutators.

In the two-dimensional quotient $V/\langle v\rangle$, the determinant
relation is
\begin{equation}\label{sym-link-exchange}
 x_k y_{k+1}=y_kx_{k+1}+dT_{k+1}.
\end{equation}
Consequently the successive mutations at $x_1,\ldots,x_{r-2}$ replace
the forward fan by the backward fan.  To specify all arrows, write
$(a,b,c)$ for $a\to b\to c\to a$.  The two link matrices are
\begin{equation}\label{sym-link-matrices}
 \sum_{j=0}^{r-2}(x_j,x_{j+1},T_{j+1}),
 \qquad
 \sum_{j=1}^{r-1}(y_j,y_{j+1},T_{j+1}).
\end{equation}
At each mutation their column gives the two monomials in
\eqref{sym-link-exchange}; induction proves the displayed final
matrix, including the rows of the $T_j$ and $d$.

The physical triangle labels $T_j$ need not be distinct occurrences.
To justify merging them, first give each occurrence a separate label.
Merging vertices other than a mutated vertex $k$ commutes with mutation
whenever the entries in column $k$ of each merging class have the same
weak sign: positive and negative parts are then additive in the
mutation formula.  At an interior step of the fan sequence the only
triangle occurrence in this column is $T_{k+1}$.  At the first step
the possible opposite-side occurrences are $T_1,T_2$, and at the last
they are $T_{r-1},T_r$.  These are distinct physical triangles if no
interior edge is self-adjacent.  If $r=3$, $T_1=T_r$ is allowed, but
the two occurrences lie on the same side and give a square.  Copies
from every other point link have zero in the current column.  Thus
every physical merging commutes with this sequence; no common
exchange factor is canceled.

For completeness, the interior triangle with slots
\[
 (a,b,c,e,f,h,T)=(210,201,120,021,102,012,111)
\]
has the three corner cycles $(a,b,T),(e,c,T),(f,h,T)$ and the
side arrows $a\to c,e\to h,f\to b$ in the side-augmented convention.
Its three point links are these corner cycles.  If the clockwise
triangle order is used for its actual determinant, the link order
above gives their simultaneous opposites; use that one global
opposite arrow convention throughout \eqref{sym-link-matrices}.
This changes no exchange binomial, since $\mu_k(-B)=-\mu_k(B)$.
No determinant is multiplied by a sign.  Across an interior arc the
side arrows cancel.  At an exposed black side one coordinate is zero,
and the prescribed spoke--center identification is the actual boundary
block of \cite[Figures 8--9]{FPsurface}, also described as $Q_3^1$ in
\cite[Section 3.5]{FPpunctures}.  The full surface matrix is therefore
the sum of the point-link matrices, with physical triangle labels
merged.  Concatenating all the link sequences proves the comparison
of the full matrices.

We now verify that these are actual seeds for every required genus and
number of marks.  Start with the polygon having edge word
\[
 a_1b_1a_1^{-1}b_1^{-1}\cdots a_gb_ga_g^{-1}b_g^{-1}C.
\]
Triangulate it from vertex $0$, with triangles $(0,i,i+1)$ for
$1\leq i\leq4g-1$, and glue the handle sides in reversed pairs.
All polygon corners are the one physical marked point.  Each interior
edge has two distinct physical incident triangles and there is just
one exposed side.  Subdividing that side by additional genuine marked
points and subdividing its triangle into a fan gives the required
triangulation for every number $m$ of marks.  Each triangle has at
most one exposed side and no internal edge is self-adjacent.

Every nonzero bipod and native tripod in this all-black $K(T)$ has
native degree three.  Every nonconstant special factor has degree at
least three; in particular there are no degree-zero loop factors in
the special families defining $z(T)$.  Thus these entries are
indecomposable specials.  They are nonzero uniformly: take a faithful
Schottky representation of the free surface group in $\mathrm{PSL}_2$,
lift to $\SL_2$, and compose with $\operatorname{Sym}^2$.  Choose
generic projective native decorations.  The finitely many distinct
lifts occurring in the triangulation then give distinct points on a
nonsingular conic, any three of which are linearly independent.  The
tripod corners are distinct lifts.  A nonzero bipod likewise uses
three distinct lifts: otherwise its internal arc would have the
same lifted endpoints as the neighboring boundary interval and
would be boundary-parallel.  For one mark the boundary word is a
nontrivial element of a torsion-free free group, so
$H^{-1}v,v,Hv$ are distinct projective lifts for a generic decoration.

There are $E=6g+m-3$ internal arcs and $t=4g+m-2$ triangles.
Before the prescribed exposed identifications there are
$2E+m+t$ nonzero degree-three entries, and each of the $m$ exposed
sides mandates one spoke--center identification.  The resulting
formal list has
\[
 2E+t=16g+3m-8
\]
entries.  The proved cardinality theorem
\cite[Theorem 12]{FPsurface} gives exactly this number of distinct
elements of $z(T)$.  Since the entries are already nonzero and
indecomposable and there are no additional factors, any further
equality would contradict that theorem.  This establishes all the
seed identifications used above.  The actual-seed theorem
\cite[Theorem 15]{FPsurface} and the triangle blocks now apply.
For a single mark the link has $12g-3$ corners and the sequence has
$12g-5$ steps; with $m$ marks the total is $12g+m-6$ steps.
These formulas are not needed for the proof, but display its uniform
finite nature.

\subsection{The disk and completion of the proof}

For an all-black disk, the original structure is Scott's Grassmannian
structure, by \cite[Theorem 8.5]{FPdisk}.  Signed reversal of the
ordered vectors is its twisted reflection, which preserves clusters
and the frozen cyclic minors and reverses the exchange arrows
\cite[Section 5]{Fraser}.  Here signed reversal means
$(v_1,\ldots,v_N)\mapsto(-v_N,\ldots,-v_1)$.  It is exactly the
reflection of the tensor construction: if a diagram has $t$ internal
trivalent vertices, total boundary degree $d$, and $e$ edges, then
$3t+d=2e$ gives $(-1)^t=(-1)^d$.  Reflection contributes the first
sign by reversing each volume tensor, while negating all arguments
contributes the second.  Hence it sends the forward construction
to the backward one with the actual normalized tensor functions.
This proves the all-black disk assertion.  The mixed disk assertion
follows from the same fork embedding and Lemma~\ref{sym-descent};
the factor-set statement in Lemma~\ref{sym-coefficients} retains
the exceptional five-point coefficient lists.  In the elementary
polynomial conventions for smaller disks described in the preliminary
section, the frozen generators are the native pairings and volume
determinants; reversing direction preserves this same set directly.

We have proved the all-black assertion in all topologies where the
original construction is defined.  The fixed fork embedding and
descent prove it for every admissible mixed signature.  For multiple
boundaries the collar argument can be repeated while leaving all
other direction choices fixed.  For one boundary its single reversal
is the entire assertion.  This proves Theorem~\ref{sym-direction}.
\section{Changing boundary colors}\label{sym-sec-colors}

\begin{theorem}\label{sym-colors}
Complementing all native colors on any collection of boundary components
preserves the mutation type of the principal mutable quiver.
\end{theorem}

The assertion concerns principal quivers.  It does not identify the
invariant fields or the coefficient functions before and after a partial
color change.  We first establish the global color comparison with the
actual native seed construction.

\subsection{Native and opposite triangle centers}

For a fixed signature and fixed proxy directions, let $\A^b$ denote the
standard construction, whose triangle centers are determinants of vector
proxies.  Let $\A^w$ denote the construction using covector-proxy centers.
The proxies themselves are unchanged.  The second construction is the
transport by global tensor duality of the standard construction for the
complementary signature; it is consequently a cluster structure in the
same invariant field.  Global duality uses the contragredient action on
all holonomies.  In particular, the original Laurent inclusion for $\R$
holds for both structures.

\begin{proposition}\label{sym-global-centers}
The native-center and opposite-center constructions give the same
cluster structure.  Their matrices agree in compatible ambient arrow
conventions.  Consequently global tensor duality transports the
standard structure for a signature to the standard structure for its
complement.
\end{proposition}

We need an elementary factor argument.

\begin{lemma}\label{sym-center-prime}
Let $R$ be a factorial domain with units $\C^*$, containing a cluster
algebra and contained in the Laurent ring of every cluster.  Suppose
the extended seed variables are pairwise nonassociate prime elements
of $R$.  Let $xw=M_1+M_2=P$ be a mutation at $x$, where $P$ is
irreducible in the Laurent ring of the other seed coordinates.  If
no initial frozen variable divides $w$ in $R$, then $w$ is irreducible
in $R$.
\end{lemma}

\begin{proof}
Localizing $R$ at all initial coordinates gives exactly their Laurent
ring: one inclusion is the assumed Laurent inclusion, and the other
follows because those coordinates belong to $R$.  In that ring
$w=P/x$ is irreducible.  If $w=fh$ in $R$, one factor, say $f$, becomes
a Laurent unit.  Factoriality and the primeness of the initial
coordinates imply that $f$ is a constant times a monomial in them
with nonnegative exponents.

No initial mutable coordinate can divide $w$ in $R$.  For $x$ itself,
the expression $w/x=w^2/P$ is not Laurent in the mutated seed, because
$P$ is a nonunit independent of $w$.  For another initial mutable
coordinate $y$, mutate $y$ in the seed already containing $w$.
Writing $yy'=P_y$, the expression $w/y=wy'/P_y$ cannot be Laurent
there: a nonunit Laurent binomial cannot divide a Laurent monomial.
The exceptional possibility $P_y=2$ would make $y$ a unit of $R$,
contrary to its assumed primeness as a nonunit.  The hypothesis excludes
all initial frozen divisors as well.  Hence $f$ is constant.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sym-global-centers}]
The disk statement is \cite[Theorem 8.11]{FPdisk}.  Suppose first that
the surface is not a disk and has at least three black native marks
on every boundary.  Choose one anchor on each boundary, triangulate
using the anchors, and then subdivide each exposed side by the remaining
marks.  We choose a regular taut triangulation: no triangle is
self-folded and every triangle has at most one exposed side.  Such
triangulations exist in this setting
\cite[Section 2.2]{FPpunctures}; for a single boundary the handle-polygon
construction in Section~\ref{sym-sec-direction} supplies one directly.
Subdivide the triangle at an exposed side into the fan from its
opposite corner.  All nonexposed triangles then have only anchor
corners.

The degree, nonvanishing, and cardinality argument used above works
unchanged for this all-black triangulation.  Explicitly, for $N$ marks
and $h$ boundaries there are
\[
 E=6g+3h+N-6,\qquad t=4g+2h+N-4
\]
internal arcs and triangles.  The nonzero degree-three entries number
$2E+N+t$ before the $N$ exposed identifications, and therefore
\[
 2E+t=3N+8(2g+h-2)
\]
after them.  Nonvanishing follows from a Schottky representation and
the conic argument, also for the rank-one free group of an annulus.
The degree-three entries cannot have nonconstant special factors of
smaller degree.  The exact cardinality theorem of
\cite[Theorem 12]{FPsurface} excludes all further identifications.
In particular, a nonexposed center and its six surrounding arc
coordinates are distinct actual seed variables.  The original
irreducibility assertion for indecomposable specials makes them
prime in the factorial invariant ring $\R$.

For an unexposed triangle with lifted corners $p,q,r$, write
\[
 a=\alpha_p(U_q),\ b=\alpha_p(U_r),\ c=\alpha_q(U_p),\quad
 e=\alpha_q(U_r),\ f=\alpha_r(U_p),\ h=\alpha_r(U_q).
\]
The vanishing $\alpha_p(U_p)=\alpha_q(U_q)=\alpha_r(U_r)=0$
gives the determinant identity
\begin{equation}\label{sym-center-exchange}
 TT^*=aef+bch,\qquad
 T=\det(U_p,U_q,U_r),\quad
 T^*=\det(\alpha_p,\alpha_q,\alpha_r).
\end{equation}
This is the actual center exchange.  Its six coordinates are distinct,
so its two monomials are coprime and their exponent difference is
primitive.  A Laurent binomial with primitive exponent difference is
irreducible: a unimodular change of exponent coordinates makes it a
unit times $1+z$.  Thus Lemma~\ref{sym-center-prime} applies once
frozen divisors are excluded.

Let $u_j$ be the anchor and $w_j$ its immediate neighbor in the selected
proxy direction on boundary $j$.  A nonexposed $T^*$ uses only these
two physical native vectors on that boundary, through transported
copies of $u_j\times w_j$.  Every coefficient on this stabilized
all-black boundary is a determinant of three consecutive natives.
Since there are at least three genuine marks, those involve three
distinct physical native coordinates.  Each coefficient therefore
has positive degree in a native coordinate in which $T^*$ has degree
zero.  The invariant ring has a nonnegative native multigrading, so
that coefficient cannot divide $T^*$.  The lemma proves that the
whole opposite center is irreducible.  This argument is the reason
for adding genuine marks before treating small boundary components.

Distinct unexposed centers are not adjacent, and their mutations
commute.  At an exposed side from $p$ to $q$, the actual identity
$\alpha_p=U_p\times U_q$ instead gives
\[
 a=0,\qquad T=b,\qquad T^*=ch.
\]
The opposite center adds no new factor.  With the reverse proxy
direction the identities are $c=0$, $T=e$, $T^*=af$.
Consequently the opposite-center factor list is precisely the list
after mutating all unexposed centers.

We also compare the full matrices.  Use the printed nine-arrow
interior block
\[
 Q=(a,b,T)+(e,c,T)+(f,h,T),
\]
and let $S$ be the three side arrows
$a\to c,e\to h,f\to b$.  Let $P$ interchange the two arc slots on
each side, namely $P=(a\ c)(b\ f)(e\ h)$.  Applying the mutation
formula to the three incoming and three outgoing center arrows gives
\begin{equation}\label{sym-center-matrices}
 PSP^{-1}=-S,\qquad
 \mu_T(Q)=PQP^{-1}-S,\qquad
 P\mu_T(Q)P^{-1}=Q+S.
\end{equation}
For instance each length-two path through $T$ supplies an arrow between
one member of $\{a,e,f\}$ and one of $\{b,c,h\}$; three cancel the
old corner arrows and the other six give exactly the right side of
the middle equality.  The opposite-color block pulled back by duality
is $PQP^{-1}$, so the difference from the mutated source is $S$.

At an exposed triangle this is an identity of the actual distilled
blocks.  For $a=0,T=b$, their arrow lists are
\[
\begin{array}{c|l}
\text{native center}&e\to c,\ c\to b,\ b\to e,\ f\to h,\ h\to b,\ b\to f\\
\text{opposite center}&e\to c,\ c\to b,\ b\to e,\ f\to h,\ h\to b,\ e\to h.
\end{array}
\]
Their difference is $e\to h+f\to b$, the surviving part of $S$.
This is the white exposed block of \cite[Figure 9]{FPsurface} after
duality; it is not a mutation at the reducible function $ch$.
The fold $c=0,T=e$ gives the same conclusion in the reverse convention.
The contributions $S$ cancel on every internal side, and on a
boundary side one endpoint is the prescribed zero function.  Hence
the entire glued matrices agree, including coefficient rows.
Merging repeated arc labels commutes with the center mutations,
since the center occurs in only its own block, its six neighboring
functions are distinct, and copies from other blocks have zero
entry in its column.

For an arbitrary original signature, expand each white mark through
the fixed physical fork and add genuine black marks until every
boundary has at least three.  Denote the resulting injective map by
$\Phi$.  The functoriality of the standard construction gives
$\Phi(\A^b)$ as a freeze/delete substructure of the stabilized
$\A^b$.  Dual transport of the same functoriality gives
$\Phi(\A^w)$ as a substructure of the stabilized $\A^w$, through the
\emph{same} $\Phi$: dualizing a fork interchanges the two allowed
fork operations, with its cyclic port order fixed, and deleting a
native coordinate dualizes to deleting its dual native coordinate.
This uses only the definition of $\A^w$, not the assertion being
proved.  The stabilized ambient structures are equal by the preceding
construction.  The embedded fraction fields of the two original
structures are $\Phi(\Frac\R)$, and their final coefficients are
the same boundary bipod factors, whose definition does not involve
the choice of center.  Lemma~\ref{sym-descent} gives equality of the
original structures; the fixed-face observation following that lemma
gives their exact induced matrices.  Together with the disk theorem,
this proves the proposition.
\end{proof}

\subsection{Primitive cross-boundary functions}

For the relative color change assume there are at least two boundary
components.  On an exterior boundary choose a same-color pair as the
anchor, using global duality simultaneously in the two models if
necessary to make it black.  Direction invariance allows either
neighbor to be used.  Its actual flag has the form
\begin{equation}\label{sym-anchor}
 (u,\beta),\qquad \beta=u\times w
 \quad\hbox{or}\quad \beta=u\times Ku.
\end{equation}
The second case is a one-point anchor.  Choose the selected boundary
holonomy $H$ as a free generator and omit the anchor boundary
holonomy.  Then $K=G_1H^{-1}G_2$, with the remaining holonomies in
$G_1,G_2$.  For fixed other data $H\mapsto K$ is an invertible change
of $\SL_3$ coordinates.  We retain this dependence throughout.

Work first on the unreduced configuration variety, a product of
vector spaces, covector spaces, and $\SL_3$ factors.  It is smooth,
irreducible and factorial.  The zero locus of $\beta$ has codimension
at least two.  This is immediate for $u\times w$.  For $u\times Ku$,
over $u\ne0$ the condition $Ku\in\langle u\rangle$ has codimension
two in $\SL_3$, while $u=0$ has codimension three.  The coordinate
change just described proves the same statement with shared
holonomy.  An invertible transport does not alter this zero locus.

\begin{lemma}\label{sym-chain}
Let $Z$ be a vector- or covector-valued polynomial with zero locus of
codimension at least two, and let $z$ be a new independent native of
the same type.  The zero locus of $z\times Z$ has codimension at
least two.  This remains true for every alternating cross-product
chain obtained by adjoining independent native leaves, beginning
with a native $p$ or an invertible transport of $p$.
\end{lemma}

\begin{proof}
Over $Z\ne0$, the equation says $z\in\langle Z\rangle$, two
conditions on the three independent coordinates of $z$.  Over
$Z=0$ the base already has codimension at least two.  Induction gives
the assertion; the initial native or transported native has zero
locus $p=0$ of codimension three.
\end{proof}

\begin{lemma}\label{sym-scalar-chain}
Let $p$ be a native target covector and $t$ a covector involving only
exterior natives and holonomies, independent of the target natives,
with $\{t=0\}$ of codimension at least two.  Let $U$ be the actual
vector proxy rooted at $p$.  Assume that the target has more than
one mark, and, if its caterpillar wraps back to its first physical
mark, assume
\begin{equation}\label{sym-terminal-condition}
 \det(H^{\pm1}p,p,t)\not\equiv0,
\end{equation}
where the action on covectors is the dual action.  Then $t(U)$ is
irreducible.  The assertion with vectors and covectors interchanged
also holds.
\end{lemma}

\begin{proof}
Read the caterpillar to its first same-color pair.  After invertible
changes of native coordinates, all intermediate leaves are independent;
only the last one can repeat the first as $H^{\pm1}p$.
If the first pair has the same color, $U=p\times r$ with $r$ an
independent native covector.  The coefficients of the linear function
$t(U)$ in $r$ vanish only where $p,t$ are proportional or $t=0$,
a set of codimension at least two.

Otherwise the next native is an independent vector $v$ and
$U=p\times(v\times X)$.  The contraction is
\begin{equation}\label{sym-chain-linear}
 t(U)=v\mathbin{\cdot}\bigl(p(X)t-t(X)p\bigr).
\end{equation}
The locus where $p,t$ are dependent again has codimension at least
two.  On its complement put $L=p\times t\ne0$.  The three
coefficients in \eqref{sym-chain-linear} vanish precisely when
$X\in\langle L\rangle$.  If $X$ is an independent native vector,
this imposes two conditions.  Otherwise $X=r\times Y$, where $r$
is a new independent covector and $Y$ is the remaining covector
chain, independent of $v,r$.  Lemma~\ref{sym-chain} treats $Y=0$.
For $Y\ne0$ the map $r\mapsto r\times Y$ has a one-dimensional
kernel and image $\ker Y$.  If $Y(L)\ne0$, the line
$\langle L\rangle$ meets this plane only at zero, so there are two
conditions on $r$.  If $Y(L)=0$, there is one condition on $r$ and
one on the base, provided $Y(L)$ is not identically zero.

That nonidentity follows from free tail leaves, or from
\eqref{sym-terminal-condition} if no such leaves remain.
For clarity, two alternating free leaves allow a covector
$w\times(s\times Z)$.  For a prescribed covector $A$ not
proportional to a nonzero $Z$, choose $w\in\ker A$ with
$Z(w)\ne0$ and $s=A/Z(w)$.  The triple-product identity gives
$w\times(s\times Z)=A$.  The tail therefore takes values in a
dense set and need not annihilate $L$.  A free terminal native has
the same property directly.  Thus the common-zero set of the
linear coefficients has codimension at least two in every case.

Off that set, the hypersurface $t(U)=0$ is the rank-two kernel
bundle of a nonzero linear functional on a trivial rank-three bundle
over an irreducible open base.  It is irreducible and reduced there.
Over the exceptional base set the full fiber has dimension at most
one less than a hypersurface component, so no extra component can
occur.  Equivalently, the linear polynomial is primitive and remains
linear over the base fraction field, and Gauss's lemma applies.
This proves irreducibility.  Interchanging the two volume forms gives
the stated dual proof with exactly the same dimension estimates.
\end{proof}

The condition \eqref{sym-terminal-condition} holds for the actual
cross-boundary spokes.  For a two-native anchor, $\beta=u\times w$
varies freely on a dense set independently of target natives and $H$.
For a one-point anchor set the other group variables to the identity,
so $K=H^{-1}$.  The legitimate specialization
\[
 H=\diag(1,2,1/2),\quad u=(1,1,1),\quad p=(1,1,0),\quad
 \beta=(3/2,-1,-1/2)
\]
gives
\[
 \det(H^{-T}p,p,\beta)=-1/4,\qquad
 \det(H^Tp,p,\beta)=1/2.
\]
The extra end-spoke transport specializes to a power of this diagonal
$H$ and retains a nonzero third coordinate of $\beta$, so the same
nonidentity holds there.  For the dual spokes with exterior native
$u$, it is the elementary nonidentity
$\det(H^{\pm1}v,v,u)\not\equiv0$.  We conclude that every raw
cross-boundary spoke is irreducible for arbitrary mixed targets.
When a spoke uses a native of the correct type it is simply a
primitive linear pairing.  This also covers monochromatic targets
with at least two marks.

\subsection{A single white target mark}

The case of one white native has no independent intermediate leaf,
and requires its own argument.  Let its covector be $\alpha$.  Its
reverse vector proxy is $w=(H^T\alpha)\times\alpha$.  The two
spokes are the quadratics
\[
 q_t(\alpha)=\det(t,H^T\alpha,\alpha),
 \qquad t=\beta\quad\hbox{or}\quad t=H^T\beta.
\]
For nonzero $t$, an identically zero quadratic forces
\begin{equation}\label{sym-quadratic-zero}
 H^T=aI+t\ell^T.
\end{equation}
Indeed, in a basis with $t=e_3$, write $H^T=(h_{ij})$.
The five coefficients are those of
\[
 -h_{21}x^2+h_{12}y^2+(h_{11}-h_{22})xy-h_{23}xz+h_{13}yz.
\]
Their vanishing is precisely \eqref{sym-quadratic-zero}.
If $t(u_*)=0$, this identity implies $Hu_*=au_*$.  For the first
spoke take $u_*=u$, and for the second take $u_*=H^{-1}u$; in the
second case $t(u_*)=\beta(u)=0$.  Each coefficient-zero locus is
therefore contained in
\[
 \{t=0\}\ \cup\ \{Hu\in\langle u\rangle\},
\]
which has codimension at least two, including the shared-holonomy
anchor in \eqref{sym-anchor}.  Notice that the translated pairing
uses $H^T\beta$, not the dual group action $H^{-T}\beta$.

Both quadratics have generic rank three.  At
$H=\diag(1,2,1/2)$, $u=(1,1,1)$ and
$\beta=u\times H^{-1}u=(3/2,-1,-1/2)$, they are
\[
 \tfrac12xy+\tfrac12xz+\tfrac94yz,
 \qquad \tfrac14xy+xz+\tfrac94yz.
\]
Their Hessian determinants are both $9/8$.  This one nonzero
determinant proves generic rank three.  A ternary quadratic of rank
three is irreducible even over the algebraic closure of the base
fraction field; the absence of a coefficient-content divisor excludes
a vertical factor.  Thus both actual spokes are irreducible.

The closing function has the exact form
\begin{equation}\label{sym-white-closing}
 C=\det(u,Hw,Hu)
 =(u\times H^{-1}u)(w)
 =\alpha(Hu)\alpha(H^{-1}u)-\alpha(u)^2.
\end{equation}
It is the same quadratic with $t=u\times H^{-1}u$ and has the same
content and generic-rank proof.  It is consequently irreducible as
well.  For at least two white target marks, the two covectors in a
proxy are independent, and the primitive linear argument of the
preceding subsection proves the corresponding statement.

\subsection{The relative color comparison}

For a mixed target, choose a cut at a transition from white to black.
Number the old marks so that $p_0$ is white and $p_1$ black, and use
forward proxies.  In the complemented signature use reverse proxies
and begin the fan at the old $p_0$, now black.  Thus both closing
triangles use a native black target vector.  Shifting the starting
spoke does not change the seam based at the exterior anchor.
For a monochromatic target use the same comparison without a
distinguished transition; the one-step shift has no effect on its
constant color word.

Write the actual completed flag at target mark $i$ as
$(U_i,\alpha_i)$, put
$a_i=\alpha_i(u)$, $b_i=\beta(U_i)$, and let $c$ denote the
nonzero coefficient on a boundary triangle.  The forward recursion is
\[
 \varepsilon_i=B:\ \alpha_i=U_i\times U_{i+1},
 \qquad
 \varepsilon_i=W:\ U_i=\alpha_i\times\alpha_{i+1}.
\]
For reverse proxies the corresponding equations use the right
endpoint:
\[
 \varepsilon_{i+1}=B:\ \alpha_{i+1}=U_i\times U_{i+1},
 \qquad
 \varepsilon_{i+1}=W:\ U_{i+1}=\alpha_i\times\alpha_{i+1}.
\]
The four spoke slots $210,120,201,102$ are
$(b_i,a_i,b_{i+1},a_{i+1})$.  The remaining actual slots are
\begin{equation}\label{sym-four-rows}
\begin{array}{c|cccc}
 &021&012&111&\text{dual center}\\ \hline
 \text{forward, left }B&0&c&a_i&cb_{i+1}\\
 \text{forward, left }W&c&0&ca_{i+1}&b_i\\
 \text{reverse, right }B&c&0&a_{i+1}&cb_i\\
 \text{reverse, right }W&0&c&ca_i&b_{i+1}.
\end{array}
\end{equation}
These equations follow from the cross-product recursions and
\eqref{sym-center-exchange}.  The white rows use the actual
opposite-center exposed block; their reducible native center is
not treated as a mutable variable.

We verify the factor list before comparing matrices.  All spokes are
irreducible by Lemma~\ref{sym-scalar-chain} and the one-white-mark
argument.  For the mixed cut the closing variable
$C=\det(u,HU_1,Hu)$ is linear in the independent native black
$U_1$, and its coefficient vector is an invertible transport of
$u\times H^{-1}u$.  Its coefficient-zero locus has codimension at
least two, proving its irreducibility.  The selected boundary has
exactly its original coefficient factors, by
\cite[Proposition 9]{FPsurface}; every exterior factor is unchanged.
Every spoke has positive selected-boundary native degree, while all
seam and exterior factors have degree zero there, so they cannot
coincide.  The only prescribed closing folds are
\eqref{sym-annulus-folds}, which are identities for every completed
target vector and hence occur identically on both sides.

There are no additional hidden identifications.  Compare the formal
factor list with that of the all-black target collar on the same marked
surface and with the same, possibly mixed, exterior.
Lemma~\ref{sym-collar-factor-list} identifies the latter list without
any additional coincidences.  It consists of $2(m+1)$ spokes,
one closing variable, the $m$ target coefficients, and that exterior
factor list, with exactly the same prescribed annulus fold.  Equations
\eqref{sym-four-rows} express every entry of $K(T)$ in these factors,
and all the factors occur.  The all-black count is the exact cardinality
$3N+8(2g+h-2)$ of \cite[Theorem 12]{FPsurface}.  The topology and
$N$ have not changed.  An additional equality of factors in the
mixed list would reduce its cardinality, contradicting that theorem.
This argument also excludes equality of the two holonomy-translated
end spokes.  It establishes the actual seed list before any matrix
comparison is made.

For explicit arrows set $a=a_i$, $A=a_{i+1}$, $b=b_i$,
$B=b_{i+1}$.  In the side-augmented convention define
\begin{align*}
 P_0 &: b\to B,\quad B\to a,\quad a\to A,\quad A\to B,\\
 R_0 &: b\to B,\quad A\to b,\quad b\to a,\quad a\to A.
\end{align*}
The four rows of \eqref{sym-four-rows} have the following complete
distilled boundary fragments:
\begin{equation}\label{sym-four-fragments}
\begin{array}{c|c|c}
 &\text{principal fragment}&\text{coefficient arrows}\\ \hline
 \text{forward }B&P_0&A\to c\to a\\
 \text{forward }W&R_0&B\to c\to b\\
 \text{reverse }B&R_0&A\to c\to a\\
 \text{reverse }W&P_0&B\to c\to b.
\end{array}
\end{equation}
They are the one-exposed-side rule of \cite[Figure 47]{FPdisk},
which depends only on the indicated endpoint color and permits
the other endpoint to have either color.  For the printed
nine-interior-arrow convention, subtract the side arrows $b\to a$
and $A\to B$ on both sides.  Its two lists become
\[
 P_{
m int}:b\to B, B\to a, a\to b, a\to A;
 \qquad
 R_{
m int}:b\to B, A\to b, a\to A, B\to A.
\]
Thus the actual slot positions, not just abstract quiver shapes,
are fixed by the comparison.

We provide the local exchange calculation including transitions.
At an internal spoke use subscripts $-,0,+$ for its neighboring
positions, suppress $0$, and write $c_-,c_+$ for the two boundary
coefficients.  The numerators of the two exchange relations are
\begin{equation}\label{sym-eight-columns}
\begin{array}{c|l|l}
 (\varepsilon_{i-1},\varepsilon_i)&\text{column at }a&\text{column at }b\\ \hline
 BB&c_-a_+b+c_+a_-b_+&a_-b_++ab_-\\
 BW&c_-a_++a_-&a_-b_++c_+a_+b_-\\
 WB&a_+b_-+c_+a_-b_+&c_-b_++b_-\\
 WW&a_+b_-+a_-b&c_-ab_++c_+a_+b_-.
\end{array}
\end{equation}
To derive them, put
\[
 T_-=\det(u,U_{i-1},U_i),\quad
 T_+=\det(u,U_i,U_{i+1}),
\]
\[
 D_-=\det(\beta,\alpha_{i-1},\alpha_i),\quad
 D_+=\det(\beta,\alpha_i,\alpha_{i+1}).
\]
The vector and covector determinant identities are
\begin{align*}
 b\det(u,U_{i-1},U_{i+1})&=b_-T_++b_+T_-,\\
 a\det(\beta,\alpha_{i-1},\alpha_{i+1})&=a_-D_++a_+D_-.
\end{align*}
Substituting the four center values in \eqref{sym-four-rows}
gives \eqref{sym-eight-columns}.  For the $BW$ column at $a$,
the original special relation has the common factor $b$; for
the $WB$ column at $b$ it has the common factor $a$.  Cancel
these prescribed special factors.  There is no such factor in
the other six columns.  This is precisely the distillation of
the local skein relations in the original construction, now
with all their factors identified.  The same local relations
hold in contractible lifts of surface triangles; no claim about
arbitrary specialization of full-flag seeds is involved.

After complementing colors and shifting the cut, the right endpoint
color in the new reverse triangle is the complement of the old left
endpoint color.  Therefore \eqref{sym-four-fragments} gives equality
of the principal boundary fragments one by one.  The closing triangle
has the same seven slots in both models:
\begin{equation}\label{sym-color-closing-table}
 (210,120,201,102,021,012,111)
 =(b_{m+1},a_{m+1},E,F,a_1,b_1,C).
\end{equation}
Its whole block, both seam slots, and the exterior attachments agree.
The same exterior factor substitutions and the same folds
\eqref{sym-annulus-folds} are applied to equal principal matrices,
so preserve their equality.  Triangle side arrows cancel along
internal arcs as before.  This proves equality of the actual
principal quivers for the forward original collar and the reverse
complemented collar, with the entire exterior attached.

\begin{proof}[Proof of Theorem~\ref{sym-colors}]
If there is only one boundary, complementing its colors is global
duality, so Proposition~\ref{sym-global-centers} proves the claim.
For at least two boundaries the relative comparison just constructed
handles a chosen component, whether monochromatic or mixed.  The
single white case is supplied by \eqref{sym-white-closing} and its
quadratic argument.  Theorem~\ref{sym-direction} puts the
complemented construction back into any requested proxy convention.
The exterior anchor can be chosen as in \eqref{sym-anchor} by applying
global duality simultaneously to the two models; the proved global
comparison transports the resulting sequence back to their standard
structures.  Repeating this one-component comparison handles any
selected collection of boundary components.  The elementary small
disk cases have empty principal mutable quivers, as in the conventions
of the preliminary section.  This completes the proof.
\end{proof}

\begin{remark}
The restriction to mutation type for a partial color change is
essential to this proof.  On an all-black collar the substitution
$\alpha_i=v_i\times v_{i+1}$ gives
\[
 \alpha_{i-1}\times\alpha_i=d_{i-1}v_i,
 \qquad \det(\alpha_i,\alpha_{i+1},\alpha_{i+2})=d_id_{i+1}.
\]
For even $m$, the exponent map $d_i\mapsto d_id_{i+1}$ has an
alternating kernel.  It cannot be used as an isomorphism of the full
coefficient fields.  The proof instead compares actual irreducible
seed factors and principal exchange matrices directly.
\end{remark}
\section{Generation with ordinary boundary decorations}\label{old-general}

In this section we prove the localized equality except when there is a
single boundary component with a single marked point.  We write
\[
 B=\A[\mathcal D^{-1}],\qquad R_D=\R[\mathcal D^{-1}],
\]
where $\mathcal D$ is generated by the original coefficient variables.
All intermediate membership assertions refer to $\A$ or to an explicitly
displayed localization of $B$.  In particular, a coefficient of a smaller
surface is not automatically a unit of $B$.

\subsection{Boundary frames and simple-arc coordinates}

The frame arguments below concern surfaces that are not disks; the disk
case is recalled separately at the end.  This excludes the small-disk
factorization exceptions from every assertion about a nonzero adjacent
coefficient.

Fix a trivialization along a lift of a boundary component.  At its $i$th
root let $u_i\in V$ and $a_i\in V^*$ be the two canonical proxies.  With
the volume conventions fixed in the preliminaries their recursion is
\begin{equation}\label{old-proxy}
 \begin{cases}
 u_i=v_i,\quad a_i=u_i\times u_{i+1},&i\text{ black},\\
 a_i=\phi_i,\quad u_i=a_i\times a_{i+1},&i\text{ white}.
 \end{cases}
\end{equation}
The recursion terminates at the first pair of equal colors.  If the
boundary has $n$ roots and monodromy $C$, then
\begin{equation}\label{old-period}
 u_{i+n}=Cu_i,\qquad a_{i+n}=a_iC^{-1}.
\end{equation}
These identities, including their transports, are used throughout.

Let $c_i$ be the nonzero special invariant of the boundary side
$(i,i+1)$; explicitly
\[
 c_i=a_{i+1}(u_i)\quad(i\text{ black}),\qquad
 c_i=a_i(u_{i+1})\quad(i\text{ white}).
\]
The special factorization theorem says that its factors are original
coefficients.  Thus every $c_i$ is a unit of $B$.

\begin{lemma}[Boundary frames]\label{old-frames}
Suppose that $i,i+1$ have the same color.  The column frame
$F=(u_i,u_{i+1},u_{i+2})$ and row frame
$G=(a_i;a_{i+1};a_{i+2})$ have determinants that are original coefficient
monomials.  For a black pair their determinants are $c_i$ and $c_ic_{i+1}$;
for a white pair they are $c_ic_{i+1}$ and $c_i$, respectively.
\end{lemma}
\begin{proof}
For a black pair put $\delta=\det(u_i,u_{i+1},u_{i+2})$ and
$\epsilon=a_{i+2}(u_{i+1})$.  Formula \eqref{old-proxy} gives
$\delta=c_i$, $\epsilon=c_{i+1}$ and
\[
 (u_i\times u_{i+1})\times(u_{i+1}\times u_{i+2})
       =\delta u_{i+1}.
\]
Pairing this vector with $a_{i+2}$ proves $\det G=\delta\epsilon$.
For a white pair the identical tensor identity on $V^*$ gives
\[
 \det G=c_i,\qquad u_i\times u_{i+1}=c_i a_{i+1},
 \qquad\det F=c_ic_{i+1}.
\]
All assertions concern the transported proxies on the specified lift.
\end{proof}

We record the geometric coordinate constructions used below.  A
\emph{positive port convention} for a simple based loop means that its
two germs, after the basepoint is opened into a small boundary interval,
are ordered so that the returning germ can be moved forward along that
interval without crossing the outgoing germ.  Each unoriented simple
loop has one of its orientations in this convention.  The conventions
are unchanged by a boundary Dehn twist.

\begin{lemma}[One strip and a later frame]\label{old-strip}
Let $x_1,x_2,x_3$ be distinct physical roots in a proper boundary interval,
and put $F=(u_{x_1},u_{x_2},u_{x_3})$.  If $H$ is the transport of a simple
based loop in the positive port convention, then the three signed
Cramer numerators of $Hu_{x_1}$ in $F$ belong to $\A$.
More generally, suppose that $y,x_1,x_2,x_3$ occur in this order in a
proper lifted boundary interval, allowing $y=x_1$.  The three Cramer
numerators of $Hu_y$ in $F$ also belong to $\A$.
Whenever $\det F$ is a unit of the ring under consideration, the
corresponding column belongs to that ring.
\end{lemma}
\begin{proof}
Move the auxiliary basepoint to the beginning of the interval.  A thin
regular neighborhood of the interval and the loop is an annular strip.
On its universal cover the relevant roots have order
\[
 x_1,x_2,x_3,Hx_1
 \quad\text{or}\quad y,x_1,x_2,x_3,Hy.
\]
The triangles joining $Hx_1$, or $Hy$, to each pair among
$x_1,x_2,x_3$ can be drawn inside one open fundamental strip.  Their
interiors therefore project injectively to the surface.  An unused
boundary root is placed outside a side by pushing that side slightly
into the collar.  When two corners have the same physical root, their
incidences are distinct; their joining side is the noncontractible based
arc.  These are precisely the repeated-corner triangles permitted in
the special-invariant construction of \cite[Section~6]{FPsurface}.
Each triangle extends to a triangulation.  After attaching its canonical
caterpillars, its tensor is the appropriate lower special invariant.
Its irreducible special factors belong to that triangulation seed.
Its value, and hence any signed Cramer numerator, belongs to $\A$.
The caterpillars may overlap; this does not change the definition of a
special invariant.

The transport assertion is also literal.  To move a based loop along a
boundary interval, take two parallel copies of the interval in a thin
collar, attach them to the two loop germs in their noncrossing order,
and round the corners.  The loop remains simple.  Move the frame along
the same interval.  If $F'=FP$ in the original trivialization, the new
matrix is $P^{-1}HP$.  Thus returning by $P$ measures the same $H$, not
a holonomy with one endpoint transported independently.  Formula
\eqref{old-period} records a crossing of the chosen boundary cut.
\end{proof}

We shall also use the dual version of Lemma~\ref{old-strip} inside the
\emph{same} original algebra.  Here is its seed interface.  An upper
special triangle with an exposed side $(i,i+1)$ reduces to a bipod when
$i$ is white.  When $i$ is black, the identity
\[
 a_i\times a_{i+1}=a_{i+1}(u_i)u_{i+1}
\]
expresses it as the product of the adjacent coefficient and the
appropriate bipod from $i+1$ to the third corner.  For a triangle with no
exposed side, the ordinary triangle relation of
\cite[equation~(5) and Figure~8]{FPsurface}, after removal of its common
special factors, is the actual mutation at its center.  The upper
triangle consists of the new mutable factor and the already present
factors.  It consequently belongs to $\A$ as an ordinary cluster
monomial.  This argument also permits repeated physical corners.
It proves the dual strip lemma using upper triangles without any
assumption about global color reversal.

The following two observations will make the subsequent generation
arguments transparent.  First, Cramer coordinates of boundary
decorations against a fixed unit proxy frame are short boundary
triangles and bipods.  When their roots lie in one interval of length at
most one period, with only its first and last roots possibly identified,
the same strip construction applies.  Thus the coordinates lie in $B$.
Second, if $\delta=\det F$ is an original coefficient unit, then
\begin{equation}\label{old-gauge}
 g_F=\diag(1,1,\delta)F^{-1}\in\SL_3(R_D).
\end{equation}
If the coordinates of all native decorations and all free holonomy
generators in $F$ lie in $B$, they do so in this determinant-one gauge.
The invariant-theoretic generators in
\cite[Theorem~1]{FPsurface}---traces of holonomy words, word-decorated
pairings, and vector and covector volumes---then belong to $B$.
This proves $R_D=B$.  Matrix inverses introduce no denominator because
they are adjugates.

\subsection{At least two boundary components}\label{old-many-boundaries}

Suppose first that the surface has at least two boundary components.
Choose roots $p,q$ on different components and a simple arc
$\eta:p\longrightarrow q$.  There are simple arcs
$\gamma_1,\ldots,\gamma_c:p\longrightarrow q$ for which
$\gamma_j\eta^{-1}$ generate the fundamental group.  To see this, take
a standard cut graph based at $p$, with simple free-generator petals and
a tree branch $\eta$ leading to $q$.  For each petal, choose its
orientation so that its returning germ can be joined to the branch in
the boundary half-disk without crossing its outgoing germ.  Rounding
this junction gives $\gamma_j$.  Each arc is required to be simple
individually; no pairwise disjointness assertion is needed.

The endpoint of a cross-boundary arc can be moved to any specified root
and any specified lift.  A partial turn is a collar slide and a whole
turn is a Dehn twist about that boundary.  The two collars are disjoint,
so the two endpoint choices are independent.  Write $T_\gamma:V_q\to
V_p$ for inverse parallel transport along $\gamma$.  Normalize the
frames of Lemma~\ref{old-frames} to determinant one by multiplying one
column or row by an original coefficient unit.  The cross-boundary
bipods give
\begin{equation}\label{old-crossmatrix}
 G_pT_\gamma F_q\in\SL_3(B).
\end{equation}
Each entry is an actual special bipod on the endpoint-slid simple arc,
multiplied by a coefficient unit.

Assume that one component, chosen as that of $p$, has at least three
physical roots.  Its frame $F_p$ uses three consecutive proxy roots
following an equal-color pair.  For each cross-boundary arc $\gamma$,
the three Cramer numerators for each column of $T_\gamma F_q$ are
special tripods.  Here one may take the interval of two boundary sides
supporting $F_p$ and the initial stem of $\gamma$.  Its thin closed
regular neighborhood is a disk.  Inside it, any two specified frame
roots and the other endpoint of $\gamma$ bound the required triangle.
The omitted root is put outside the triangle.  This uses the fixed
two-side interval, which is shorter than a period, rather than its
complement.  Moving the $q$-end lift moves this entire construction by
a twist.  Consequently
\begin{equation}\label{old-crosscramer}
 L_\gamma=F_p^{-1}T_\gamma F_q\in\SL_3(B).
\end{equation}
The matrices $L_{\gamma_j}L_\eta^{-1}$ are all free generators in the
$F_p$ gauge.

For completeness, both types of native decoration can be recovered
without treating $G_p$ as $F_p^{-1}$.  Vectors off the $p$-component use
the Cramer construction just given.  For a vector $v$ on that component,
pair it along a cross-boundary arc with $G_q$, and multiply the resulting
column by $(G_qT_\eta^{-1}F_p)^{-1}$.  A native covector off the
$q$-component can first be paired along an arc with $F_q$, then its row
is multiplied by $L_\eta^{-1}$.  Covectors on the $q$-component pair
directly across to $F_p$.  The paths used in these four constructions
may differ from the original cut-system paths by holonomy words, all
of whose matrices have already been obtained.  Thus all native
coordinates belong to $B$, and \eqref{old-gauge} finishes this case.

It remains to treat the case when every component has one or two roots.
The nonalternating condition makes each such component monochromatic.
If the $p$-component is black, use the determinant-one frame $G_p^{-1}$.
Put $K_\gamma=G_pT_\gamma F_q$.  Equation
\eqref{old-crossmatrix} gives $K_\gamma\in\SL_3(B)$ and
$K_{\gamma_j}K_\eta^{-1}$ gives the free generators.  Pair each required
covector proxy $a_r$ on the $p$-component across to $F_q$, then multiply
by $K_\eta^{-1}$.  This recovers its row in the chosen gauge, including
the predecessor lifts.  The black recursion gives
\begin{equation}\label{old-low-cross}
 u_r=\frac{a_{r-1}\times a_r}
              {\det(u_{r-1},u_r,u_{r+1})}.
\end{equation}
Its denominator is an original adjacent coefficient unit.  Hence all
native vectors of the base component and its proxy frame are recovered.
Vectors on other components pair directly across with $G_p$; covectors
there pair with the recovered $F_p$, whose known determinant is a unit.

If the base component is white, use $F_p$ instead.  The matrices
$Q_\gamma=G_qT_\gamma^{-1}F_p$ belong to $\SL_3(B)$, and
\[
 Q_\eta^{-1}Q_\gamma
       =F_p^{-1}T_\eta T_\gamma^{-1}F_p
\]
generate the same free group, with generators possibly inverted.
Cross-boundary pairings recover the required $u_r$ on the base
component.  The dual identity
\[
 a_r=\frac{u_{r-1}\times u_r}
              {\det(a_{r-1},a_r,a_{r+1})}
\]
then recovers its native covectors and $G_p$.  Covectors on the other
components pair with $F_p$, and vectors pair with this recovered $G_p$.
This is a calculation in the original white decoration algebra.
In every case the criterion following \eqref{old-gauge} proves
\begin{equation}\label{old-multiple-conclusion}
 B=R_D\qquad\text{if there are at least two boundary components}.
\end{equation}

\subsection{A root slice in the ordinary cluster algebra}\label{old-root-section}

The remaining arguments use a particular consequence of the freezing
theorem.  We state all assumptions, including those controlling
coefficient inverses.  Let $\A\subset R\subset U_{\mathrm{ext}}$ be
domains, where $\A$ is an ordinary geometric-type cluster algebra and
$U_{\mathrm{ext}}$ is the intersection of Laurent rings with the
original coefficients also inverted.  Suppose an actual seed contains
a frozen variable $s$ and a mutable variable $\ell$, and that a locally
nilpotent derivation $E$ of $R$ satisfies
\begin{equation}\label{old-root-coordinates}
 E=\ell\frac{\partial}{\partial s}
\end{equation}
in its rational function field.  In particular it fixes all other seed
coordinates.

\begin{lemma}[Ordinary root slice]\label{old-slice}
Under these assumptions the mutable support of the $s$-row is contained
in $\{\ell\}$.  The finite Taylor operation
\begin{equation}\label{old-taylor}
 \pi_E(z)=\sum_{k\geq0}\frac{(-s/\ell)^k}{k!}E^kz
\end{equation}
is a homomorphism $R[\ell^{-1}]\to(\ker E)[\ell^{-1}]$ and satisfies
$\pi_E(\A)\subset\A[\ell^{-1}]$.
For an ordinary cluster monomial $z$ of maximal $E$-degree $d$,
\begin{equation}\label{old-homogeneous-slice}
 S_E(z)=\ell^d\pi_E(z)\in\A,
 \qquad E^{(d)}z=E^dz/d!\in\A.
\end{equation}
When the $s$--$\ell$ entry is nonzero, each nonzero expression in
\eqref{old-homogeneous-slice} is an ordinary cluster monomial up to a
nonzero scalar.  No assertion is made here about intermediate
derivatives of arbitrary elements of $\A$.
\end{lemma}
\begin{proof}
If another mutable $x_j$ has a nonzero $s$-row entry of absolute value
$m$, its exchange numerator has one term $s^mM$ and one term independent
of $s$.  Applying the maximal divided derivative to the new variable
gives $\ell^mM/x_j\in R$.  In the $j$-mutated seed this has the nonunit
exchange binomial in its denominator and a Laurent monomial in its
numerator.  Such a binomial does not divide a Laurent monomial.
This contradicts $R\subset U_{\mathrm{ext}}$.  The row-support
assertion follows and persists along all mutations avoiding $\ell$.

Assume first that the remaining entry is nonzero.  Reversing all arrows
does not change any exchange relation; choose that convention so that
$s$ has positive exponent in $\widehat y_\ell$.  In the separation
formula $z=x^gF_z(\widehat y)$ the lowest $s$-face is precisely the
$n_\ell=0$ face of $F_z$.  The freezing theorem
\cite[Theorem~5.11]{Qin} says that this face is a localized cluster
monomial reached by a mutation word avoiding $\ell$.  This application
does not require a rank assumption on the original matrix.  Indeed,
append an identity matrix of new frozen rows, so that the extended
matrix has full column rank.  Lift the given mutation word and its
cluster monomial, apply the full-rank theorem, and specialize every
new coefficient to $1$.  Each exchange relation specializes to the
original relation, and taking the $n_\ell=0$ face commutes with this
specialization.  The resulting mutation word still avoids $\ell$.

Local nilpotence and \eqref{old-root-coordinates} imply that $z$ is a
polynomial in $s$ over the field generated by the other seed
coordinates.  Thus its lowest $s$-exponent is nonnegative.  If it is
positive, \eqref{old-taylor} is zero; otherwise \eqref{old-taylor} is
the freezing face.  Its only potentially negative mutable exponent in
the output seed is that of $\ell$.

We check the original frozen exponents separately.  For an original
frozen variable $d_0$, take the formal $d_0$-adic valuation in the
initial rational function field.  Under a mutation the other residual
coordinates remain algebraically independent.  If the $d_0$-row entry
is nonzero, the residual exchange numerator is one nonzero monomial;
if it is zero, it is the sum of two positive monomials in independent
residual coordinates.  It is nonzero in either case.  The new residual
variable is that numerator divided by the old residual variable,
which is a birational change of coordinates.  Induction proves that
each mutable has $d_0$-value zero, and the valuation of a Laurent
polynomial in any seed is its lowest $d_0$-exponent.  Ordinary cluster
monomials have nonnegative such exponents.  Selecting an $s$-face does
not introduce any negative exponent of another original frozen
variable.  The constant face has $s$-exponent zero.  Hence the frozen
exponents of the output monomial are nonnegative, proving
$\pi_E(z)\in\A[\ell^{-1}]$.

Since $E(s/\ell)=1$, the finite Taylor formula is a homomorphism by
Leibniz's rule.  This proves the assertion for all of $\A$.
The homogeneous expression in \eqref{old-homogeneous-slice} belongs
to $R$, as is clear from its finite sum with polynomial coefficients.
It is a localized cluster monomial in the output seed.  If its
$\ell$-exponent were negative, mutation at $\ell$ would introduce a
nonunit exchange-binomial denominator that cannot divide its monomial
numerator, contradicting $R\subset U_{\mathrm{ext}}$.  The formal
valuations already exclude negative original frozen exponents.  This
proves the first assertion of \eqref{old-homogeneous-slice}.

Apply the same freezing theorem with the opposite arrow convention to
select the highest $s$-face.  Its monomial is $s^d$ times the leading
$s$-coefficient.  Multiplying by $\ell^ds^{-d}$ gives $E^{(d)}z$.
In the initial Laurent expansion this deletes the highest $s$-power
and introduces only a nonnegative power of $\ell$.  All original
frozen valuations are still nonnegative.  This expression belongs to
$R$; the same neighboring-seed argument excludes a negative
$\ell$-exponent in the output seed.  It is an ordinary cluster
monomial up to scalar.

Finally, if the $s$-row is zero, every mutable variable in every seed is
independent of $s$.  A cluster monomial has the form $s^dM$ with $M$
independent of $s$.  Its slice is $0$ for $d>0$ and $M$ for $d=0$;
its highest divided derivative is $\ell^dM\in\A$.
This proves exactly the membership assertions stated, without claiming
compatibility of $\ell$ with the factors of $M$.
\end{proof}

We will use the following recognition principle only when polynomial
Laurentness in the original coefficients has been separately verified.

\begin{lemma}[A regular binomial]\label{old-binomial}
Assume \eqref{old-root-coordinates}, with nonzero $s$--$\ell$ entry,
and suppose $R$ is contained in every Laurent ring with the original
coefficients kept polynomial.  Let $z$ be an ordinary cluster monomial
with $E(z)=0$.  Suppose a nonnegative grading has
$\deg z=0$ and positive degrees on $s,\ell,d_0$, where $d_0$ is an
original frozen variable fixed by $E$.  If
\begin{equation}\label{old-binomial-relation}
 \ell w=d_0^k+sz,\qquad k>0,\quad w\in R,
\end{equation}
then $w\in\A$.
\end{lemma}
\begin{proof}
Lemma~\ref{old-slice}, applied to the invariant monomial $z$, places
$z$ in a seed reached without mutating $\ell$.  It is an ordinary
monomial there.  The grading excludes $s,\ell,d_0$ from that monomial.
Let $P$ be the actual exchange polynomial at $\ell$ in this seed.
Laurentness of $w$ in the adjacent seed implies that $P$ divides
$Q=d_0^k+sz$ in the Laurent polynomial ring in all the other variables.
The exponent difference of the two terms of $Q$ has $s$-coordinate
$1$.  It is primitive, so $Q$ is an irreducible Laurent binomial.
The nonzero $s$--$\ell$ entry makes $P$ a nonunit.  Thus $P$ and $Q$
are associates and $w$ is a Laurent monomial in the adjacent seed.
Polynomial Laurentness excludes its negative frozen exponents.  Any
negative exponent at a nonzero mutable column produces a nonunit
exchange denominator in its neighbor, which a monomial numerator
cannot cancel.  At an isolated column the exchange is $xx'=2$, and a
negative power is a scalar multiple of a power of $x'$.  Therefore
$w$ belongs to the ordinary cluster algebra in all cases.
\end{proof}

\subsection{A monochromatic boundary with at least three roots}
\label{old-monochromatic}

Let the only boundary be black with $n\geq3$ roots, and write
$v_{i+n}=Cv_i$.  Put $F_i=(v_i,v_{i+1},v_{i+2})$ and
$\delta_i=\det F_i$.  All $\delta_i$ are original cyclic coefficients.
The transition matrix is
\begin{equation}\label{old-cyclic-frame}
 P_i=F_i^{-1}F_{i+1}=
 \begin{pmatrix}
 0&0&\delta_{i+1}/\delta_i\\
 1&0&-\det(v_i,v_{i+2},v_{i+3})/\delta_i\\
 0&1&\det(v_i,v_{i+1},v_{i+3})/\delta_i
 \end{pmatrix}.
\end{equation}
Its two additional numerators are boundary triangles.  For $n=3$ their
first and fourth roots are the same physical point on consecutive
lifts; they are the repeated-corner triangles in the boundary collar.
For $n\geq4$ the four roots lie in a short interval.  Thus $P_i$ lies
in $\GL_3(B)$, with determinant $\delta_{i+1}/\delta_i$.  In particular
\[
 F_1^{-1}CF_1=P_1\cdots P_n\in\SL_3(B).
\]

Take a simple based-loop free generating system from the bands of a
disk-and-bands presentation, and orient its loops in the positive port
convention.  For its matrix $H$ in the $F_1$ gauge, set $Q_1=P_1$ and
$Q_2=P_1P_2$.  Lemma~\ref{old-strip}, with simultaneous movement of
the loop and frame, gives the three columns
\[
 c_0=He_1,\qquad c_1=(Q_1^{-1}HQ_1)e_1,
 \qquad c_2=(Q_2^{-1}HQ_2)e_1
\]
in $B^3$.  Since $Q_1e_1=e_2$ and $Q_2e_1=e_3$,
\begin{equation}\label{old-three-columns}
 H=(c_0\mid Q_1c_1\mid Q_2c_2)\in\SL_3(B).
\end{equation}
The other decorations have short-boundary Cramer coordinates in the
same frame.  Equation \eqref{old-gauge} gives $R_D=B$.
For a white boundary carry out these formulas in $V^*$ with transport
$H^{-T}$ and $C^{-T}$.  The upper-triangle argument following
Lemma~\ref{old-strip} places every numerator in the original algebra.
The resulting inverse-transpose matrices recover the original matrices
by adjugate and transpose.  Thus the same conclusion holds for a white
boundary, without a color-duality assumption.

\subsection{Actual boundary roots at a color change}\label{old-ears}

Suppose now that the single boundary is mixed and has at least three
roots.  At a color change let $x$ be the native decoration at the center
of three consecutive roots and let $y$ be the proxy of the same
representation type at the following root.  Its caterpillar terminates
at a same-color pair before returning to $x$.  Hence it is independent
of $x$, and
\begin{equation}\label{old-nonlinear-root}
 E=y\cdot\partial_x
\end{equation}
is an equivariant locally nilpotent derivation of the native invariant
ring.  Every outside caterpillar reaching $x$ contains it only through
$x\times y$, so all outside proxies are fixed.

Here is the actual ear computation.  If $x$ is black, let the preceding
native covector be $a$, and the following covector proxy be $b$, with
$b(y)=0$.  Set
\[
 c=x\times y,\quad v=a\times c,\quad
 s=a(x),\quad\ell=a(y),\quad t=b(x).
\]
Then $v=\ell x-sy$, and $E$ fixes $a,b,y,c,v,\ell,t$ while
$E(s)=\ell$.  The nonzero ear bipods are $s,t,\ell,\ell t$; the lower
triangle is zero.  If $x$ is white, the preceding decoration $a$ is a
vector and $b$ is the following vector proxy.  Set
\[
 c=x\times y,\quad v=a\times c,\quad
 s=x(a),\quad\ell=y(a),\quad t=x(b).
\]
Now $y(b)=0$, and the opposite diagonal and lower triangle both equal
$v(b)=\ell t$.  The other nonzero bipods again factor through
$s,t,\ell$.  These identities give the same conclusion in the original
white algebra.

The short diagonal $\ell$ is the irreducible direction of the special
bipod in the local factorization and surface seed rules of
\cite{FPdisk,FPsurface}; its reverse
direction has the factor $t$.  For three distinct physical roots in
positive genus it is a mutable factor.  Complete this ear to a
triangulation.  The kernel of a locally nilpotent derivation in
characteristic zero is factorially closed: the maximal derivative
degrees of nonzero products add.  Thus the fixed outside special
invariants have fixed irreducible factors.  The actual seed has exactly
$E=\ell\partial_s$.  Lemma~\ref{old-slice} applies.

At the start of a black run write the consecutive roots as $w,p,q,r$,
where $w$ is white and $p,q$ are black.  Put
\begin{equation}\label{old-run-frame}
 F=(p,q,u),\quad u=u_r,\quad
 \delta=\det F,\quad\epsilon=a_r(q),\quad\lambda=a_r(p).
\end{equation}
Both $\delta$ and $\epsilon$ are old coefficient units, and
$a_r=(\lambda,\epsilon,0)$ in this frame.  The ear at $p$ gives the
actual root $q\partial_p$, fixing $q,u,a_r,p\times q$.  The strip
lemma gives $Hp$.  In addition the following are actual ordinary
cluster monomials, up to their orientation signs:
\[
 X_1=\det(Hp,q,u),\qquad X_3=\det(p,q,Hp),\qquad Y=a_rHp.
\]
Each has degree at most one for this root.  Their maximal derivatives
are $\det(Hq,q,u)$, $\det(p,q,Hq)$ and $a_rHq$.
By Lemma~\ref{old-slice} these belong to $\A$.  Consequently
\begin{equation}\label{old-first-two}
 Hp,Hq\in B^3,\qquad
 (Hq)_2=\frac{a_rHq-\lambda(Hq)_1}{\epsilon}.
\end{equation}
All matrices here refer to the same fixed boundary trivialization.

If $r$ is white, write $u=a_r\times a_{r+1}$.  The based special bipod
$a_rHu$ is an ordinary cluster monomial for either of the two
endpoint-incidence directions.  The white root
$a_{r+1}\partial_{a_r}$ fixes $u$ and has maximal derivative
$a_{r+1}Hu$.  Write the two row coordinates as
$a_r=(\lambda,\epsilon,0)$ and $a_{r+1}=(\mu,\nu,0)$.  The physical
volume of $F$ is $\delta$, so
$\lambda\nu-\epsilon\mu=\delta$.  Hence
\begin{equation}\label{old-two-output}
 (Hu)_1=\frac{\nu(a_rHu)-\epsilon(a_{r+1}Hu)}{\delta},\qquad
 (Hu)_2=\frac{\lambda(a_{r+1}Hu)-\mu(a_rHu)}{\delta}
\end{equation}
belong to $B$.  This supplies two entries, not a third independent row.

\subsection{The three-root signature $BBW$}\label{old-bbw}

Let the native decorations be $p,q,\phi$ in that order.  In positive
genus the boundary loop is noncontractible.  Write
\[
 u=\phi\times C(p\times q),\quad F=(p,q,u),\quad
 \delta=\det F,\quad s=\phi(q),\quad t=\phi(Cp),\quad\ell=\phi(p).
\]
Here $C(p\times q)$ denotes the transported covector
$(p\times q)C^{-1}$.  The three original coefficients are
$\delta,s,t$.  In the $F$ gauge, $\phi=(\ell,s,0)$.  The first column
of $C$, its reverse-ear bipod $\beta=\phi Cq$, and its based
white-root bipod $\theta=\phi Cu$ belong to $B$ by their actual
one-period arcs.  Write the first column as $(a,d,g)^T$.  The identity
$C^{-1}u=\beta p-tq$, together with $\det C=1$, gives
\begin{equation}\label{old-bbw-matrix}
 C=\begin{pmatrix}
 a&\beta a/t&a\theta/t-s\\
 d&\beta d/t&d\theta/t+\ell\\
 g&(\beta g-1)/t&i
 \end{pmatrix},\qquad \ell a+sd=t.
\end{equation}
For example the top two entries $c,f$ of its third column are determined
by $af-dc=t$ and $\ell c+sf=\theta$.  All entries except $i$ are
therefore known in $B$.

Use the ear $(p,q,\phi)$ and its actual root $E=p\partial_q$.
Outside this ear the proxies are $p,p\times q,\phi,u$, all fixed by
$E$; its local nonzero factors are $\delta,s,\ell$.  The pairing
$\ell$ is irreducible and mutable, so this is an actual seed with
$E=\ell\partial_s$.
Consider the simple $q$-to-$q$ arc parallel to the boundary, with the
incoming vector on the previous lift and covector proxy $q\times u$
on the current lift.  Its special bipod is
\begin{equation}\label{old-bbw-j}
 J(q)=\det(q,u,C^{-1}q)\in\A.
\end{equation}
The arc is drawn by two disjoint radial approaches to the inner edge of
a thin collar; it spans one period.  The caterpillar $u$ is an endpoint
decoration, not a third endpoint requiring a longer triangular
interval.  Completing this arc to a triangulation proves that $J(q)$
is an ordinary cluster monomial.

Since $E(u)=0$,
\[
 J(q+kp)=J(q)+kJ_\times+k^2J(p),
\]
where
\[
 J(p)=\det(p,u,C^{-1}p),\qquad
 J_\times=\det(p,u,C^{-1}q)+\det(q,u,C^{-1}p).
\]
Lemma~\ref{old-slice} gives $J(p)\in\A$ and
\[
 S=\ell^2J(q)-\ell sJ_\times+s^2J(p)\in\A.
\]
If the degree drops, the displayed expression is a nonnegative power
of $\ell$ times the corresponding homogeneous slice, so this
membership assertion remains valid.  Define
\[
 L=(\ell^2J(q)+s^2J(p)-S)/s=\ell J_\times\in B.
\]
Using entries $a,b,c;d,e,f;g,h,i$ for $C$, expansion of the inverse
matrix gives
\[
 J(p)/\delta=di-fg,\quad
 J_\times/\delta=(e-a)i+cg-fh,\quad e=\beta d/t.
\]
Consequently all quantities on the right in the following formulas
belong to $B$:
\begin{equation}\label{old-bbw-trace}
 D_0=J(p)/\delta+fg=di,\quad
 A_0=\ell(\beta/t)D_0-L/\delta+\ell(cg-fh)=\ell ai,
 \quad i=(A_0+sD_0)/t.
\end{equation}
Only $\delta,s,t$ have been inverted.  Thus $C\in\SL_3(B)$.

To recover a general simple handle matrix $H$, use the reverse ear
$(\phi C,p,q)$.  The actual root is $q\partial_p$; its active
coefficient is $t$ and its diagonal is $\beta=\phi Cq$.  Its outside
proxies are fixed because $p\times q$ is fixed.  The diagonal is an
irreducible pairing after the invertible coordinate change $q\mapsto
Cq$, and the actual seed has $q\partial_p=\beta\partial_t$.
Formula \eqref{old-first-two}, now with $a_r=\phi$, gives $He_1,He_2$
in $B^3$.  A boundary Dehn twist gives the simple matrix
$T=CHC^{-1}$ with the same two columns known.  The third row of
\eqref{old-bbw-matrix}$^{-1}$ is $(-d/t,a/t,0)$.  Put
\[
 V_j=C^{-1}Te_j-(C^{-1})_{1j}He_1-(C^{-1})_{2j}He_2,
 \qquad j=1,2.
\]
Then $V_1=-(d/t)He_3$ and $V_2=(a/t)He_3$.  Therefore
\begin{equation}\label{old-bbw-twist}
 He_3=-sV_1+\ell V_2\in B^3.
\end{equation}
All native decorations have known coordinates in $F$.  Equation
\eqref{old-gauge} proves $R_D=B$ for $BBW$.
The calculation for $WWB$ takes place in $V^*$, using the directly
checked white ear and original upper special triangles.  Every displayed
formula is a tensor identity there; it recovers $H^{-T}$ and hence
$H$.  It is therefore a proof in the original $WWB$ algebra.

\subsection{Two disjoint equal-color edges}\label{old-two-edges}

Suppose a mixed boundary has two vertex-disjoint monochromatic edges.
If it has a black edge, choose $p,q$ at the start of a black run and
use $F=(p,q,u_r)$ from \eqref{old-run-frame}.  Choose a second
monochromatic pair $s,t$ disjoint from $p,q$, occurring after $r$ and
before $p$ returns.  Let $v$ follow $t$.  By Lemma~\ref{old-frames},
$F'=(u_s,u_t,u_v)$ is a vector proxy frame with original coefficient
determinant, whether the second pair is black or white.
The root $r$ precedes $s$, or equals it.  The interval from $r$ to $v$
is proper; at worst $v=Cp$, still before the next lift of $r$.
Lemma~\ref{old-strip} therefore recovers $Hu_r$ in $F'$.  Every Cramer
entry of $P=F^{-1}F'$ is a boundary triangle using roots between $p$
and $Cp$ inclusive.  Its determinant is a ratio of original coefficient
units.  Thus $P\in\GL_3(B)$ and $Hu_r$ returns to a known column in
the original $F$ gauge.  Together with \eqref{old-first-two}, this
recovers every simple free holonomy matrix.  Short-boundary coordinates
and \eqref{old-gauge} finish the proof.

If there is no black edge, choose a white run and use the row frames
of Lemma~\ref{old-frames}.  The white-root computation above and the
original upper-triangle version of Lemma~\ref{old-strip} give the same
three columns for the inverse-transpose transport.  Adjugate and
transpose recover the original matrices.  This also treats cases with
two white edges and isolated black roots.

\subsection{One run of length two and an arbitrary alternating tail}
\label{old-run-two}

The remaining length-two black-run signatures have order
\[
 p,q,a_1,v_1,a_2,v_2,\ldots,a_{m-1},v_{m-1},a_m,
\]
with black vectors $p,q,v_j$ and white covectors $a_j$.  The case $m=1$
is the $BBW$ case already proved.  Suppose $m\geq2$.  Set
\begin{align*}
 b_0&=p\times q,& b&=Cb_0=(Cp)\times(Cq),\\
 u_m&=a_m\times b,&
 u_j&=a_j\times(v_j\times u_{j+1})\quad(1\leq j<m).
\end{align*}
Use $F=(p,q,u_1)$ and put
\[
 \Delta=\det F,\quad s=a_1(q),\quad
 r_j=a_j(v_j),\quad\beta_j=a_{j+1}(v_j),\quad t_m=a_m(Cp).
\]
These are original coefficient units.  All native decoration
coordinates in $F$ lie in $B$, by the short-boundary constructions
following Lemma~\ref{old-strip}.  In particular the covector proxy
immediately after $a_1$ has known coordinates.  Equations
\eqref{old-first-two} and \eqref{old-two-output} show that every entry
of the boundary matrix $C$ except
\[
 G=C_{33}
\]
lies in $B$.  They give the same partial entries for every positive-port
simple matrix $H$.  The physical volume of $F$ is $\Delta$; in these
coordinates $b$ is $\Delta$ times the usual coordinate cross product
of $Cp,Cq$.  In particular
\begin{equation}\label{old-tail-cross}
 (a\times b)_F=a(Cq)Cp-a(Cp)Cq
\end{equation}
for any covector $a$.

Define the following known elements:
\[
 \eta_j=b(v_j),\quad \mu_i=b_0(a_i\times b),\quad
 t_i=a_i(Cp),\quad s_i=a_i(q),\quad
 \beta=a_1(Cq),\quad k=\prod_{j=1}^{m-1}(-\beta_j).
\]
The element $k$ is an original coefficient unit.  We need an identity
inside $B$, rather than only a relation modulo an ideal extended to
$R_D$.  Temporarily represent covectors as columns and put
\[
 S_j=a_{j+1}v_j^T-\beta_j I.
\]
The covector proxy immediately after $a_1$ is
$b_1=S_1\cdots S_{m-1}b$.  The elementary telescoping identity is
\begin{equation}\label{old-telescope}
 b_1=kb+\sum_{j=1}^{m-1}\eta_j
       \left(\prod_{l>j}(-\beta_l)\right)
             S_1\cdots S_{j-1}a_{j+1}.
\end{equation}
Indeed expand the product by selecting, at its last non-scalar factor,
$a_{j+1}v_j^T$ instead of $-\beta_jI$.
All coefficient vectors in this expression have coordinates in $B$.
Taking the cross product with $a_1$ and using
\eqref{old-tail-cross} yields explicitly defined vectors $R_j\in B^3$
with
\begin{equation}\label{old-tail-vector}
 e_3=k(\beta Cp-t_1Cq)+\sum_j\eta_jR_j.
\end{equation}
Pairing with $b_0$ gives
\begin{equation}\label{old-tail-scalar}
 \Delta=k\mu_1+\sum_j\eta_jd_j,\qquad d_j=b_0(R_j)\in B.
\end{equation}
In particular $(\eta_1,\ldots,\eta_{m-1},\mu_1)=B$.

We now give a finite cover on which $G$ belongs to the corresponding
localization of $B$.  Its elements are
\begin{equation}\label{old-tail-cover}
 \eta_1,\ldots,\eta_{m-1},\quad
 f_1=\mu_1t_1,\quad x=C_{12},\quad
 \rho=(a_m)_3(v_{m-1})_3,\quad f_m=\mu_ms_m.
\end{equation}
An identically zero member gives an empty open set.

On the $\eta_j$-open, use the frame $(v_j,Cp,Cq)$.  It has determinant
$\eta_j$, and all of its columns are already known in $F$.  The input
root $a_1$ precedes the three frame roots in the proper interval
$[a_1,Cq]$.  Lemma~\ref{old-strip} recovers $Hu_1$ for any simple $H$,
so it recovers all of $H$, including $G$ for $H=C$.

Retain the smaller signature $(p,q,a_1)$.  Its three frozen functions
are $\mu_1,s,t_1$, and its ordinary algebra embeds in $\A$ by the
deletion theorem \cite[Theorem~18]{FPsurface}.  The successive
deletions remain nonalternating because they retain $p,q$.  The $BBW$
result therefore puts $\tr C$ in $B[(\mu_1t_1)^{-1}]$.  The retained
signature $(p,q,a_m)$ similarly puts $\tr C$ in
$B[(\mu_ms_m)^{-1}]$, since its third frozen $t_m$ is already a unit.
Subtracting the known $C_{11}+C_{22}$ gives $G$ on these two opens.

The based boundary-parallel bipod at $q$, with the same incidences as
\eqref{old-bbw-j}, is
\[
 J_q=\det(q,u_1,C^{-1}q)\in\A.
\]
Its arc has one period and its long caterpillar is attached at its
endpoint.  The cofactor identity is
\begin{equation}\label{old-tail-cofactor}
 J_q/\Delta=(C^{-1})_{12}=C_{13}C_{32}-C_{12}G.
\end{equation}
This proves $G\in B[x^{-1}]$.  Finally let $v=v_{m-1}$ and $a=a_m$.
Since $v$ precedes $a$, the interval from $a$ to $Cv$ is shorter than
one period.  Its inner parallel arc is an actual distinct-endpoint
special bipod, with native decorations at both ends.  Thus
$Z=aCv\in\A$.  Expanding it gives
\[
 Z=K+\rho G,\qquad
 K=\sum_{(i,j)\ne(3,3)}a_iC_{ij}v_j\in B.
\]
Therefore $G\in B[\rho^{-1}]$.

We prove that \eqref{old-tail-cover} generates the unit ideal of $B$.
Suppose that a prime ideal contains all its entries, and compute in
the fraction field of the quotient.  Every function used below is
already known to lie in $B$; $G$ will not occur.  If all $\eta_j$ vanish,
\eqref{old-tail-scalar} gives $k\mu_1=\Delta$, so $\mu_1\ne0$.
The vanishing of $f_1$ forces $t_1=0$.  Equation
\eqref{old-tail-vector} becomes $e_3=k\beta Cp$, whence
\[
 Cp=(0,0,c)^T,\qquad c=(k\beta)^{-1}\ne0.
\]
The vanishing of $x$ lets us write $Cq=(0,d,h)^T$.  Since
$a_1=(\ell,s,0)$, we have $\beta=sd$ and $d\ne0$.
The original unit $t_m=a_m(Cp)=c(a_m)_3$ makes $(a_m)_3\ne0$.
The vanishing of $\rho$ forces $v_3=0$.  Now
$b=\Delta(-cd,0,0)$ and $\eta_{m-1}=b(v)=0$, so also $v_1=0$.
The original unit $\beta_{m-1}=a_m(v)=(a_m)_2v_2$ makes
$s_m=(a_m)_2\ne0$.  Formula \eqref{old-tail-cross} gives
\[
 \mu_m=\Delta cd(a_m)_2\ne0.
\]
This contradicts $f_m=0$.  No prime contains the entire list, so it
generates $B$.  This argument uses exact $B$-valued identities and
requires no assertion about extending primes from $B$ to $R_D$.
Membership on a finite principal cover implies membership in the
ring: for $z\in\Frac B$ with $z\in B[f_i^{-1}]$, choose a common
exponent $N$ with $f_i^Nz\in B$; the $f_i^N$ still generate the unit
ideal.  We conclude that $G\in B$, hence $C\in\SL_3(B)$.

It remains to recover every handle matrix, not just the boundary
matrix.  Set $N=C^{-1}\in\operatorname{Mat}_3(B)$ and
$I=(\eta_1,\ldots,\eta_{m-1})$.  Applying $e_3^TN$ to
\eqref{old-tail-vector} gives $N_{33}\in I$.  The $(3,3)$ entry of
$NC=I$ consequently gives
\begin{equation}\label{old-tail-second-cover}
 (\eta_1,\ldots,\eta_{m-1},N_{31},N_{32})=B.
\end{equation}
For a simple $H$, the boundary twist $T=CHC^{-1}$ is simple with the
same ports.  The first two columns of both matrices are known, and
\begin{equation}\label{old-general-twist}
 N_{3j}He_3=NTe_j-N_{1j}He_1-N_{2j}He_2,
 \qquad j=1,2.
\end{equation}
This recovers $He_3$ on the two $N_{3j}$-opens.  The whole $H$ was
already recovered on the $\eta_j$-opens.  Cover
\eqref{old-tail-second-cover} gives $H\in\SL_3(B)$ globally.
The gauge criterion proves $R_D=B$ for every length-two black run.

For a unique white run, execute this proof in $V^*$ with transports
$C^{-T},H^{-T}$.  The two retained $BBW$ calculations become the
original $WWB$ calculation of Section~\ref{old-bbw}.  Every triangular
probe is an original upper triangle, every nonlinear ear is the white
ear of Section~\ref{old-ears}, and every other probe is a bipod in the
original algebra.  The telescope and prime-ideal argument are tensor
identities in that representation.  They give all inverse-transpose
matrices and therefore all original matrices.  This proves the
length-two white-run case as well.

\subsection{One run of length three}\label{old-run-three}

Consider the order
\[
 p,q,r,a_1,v_1,a_2,\ldots,v_{m-1},a_m
\]
with its initial three black roots.  Use $F=(p,q,r)$,
$\Delta=\det F$, and let $u=(u_1,u_2,u_3)^T$ be the vector proxy at
$a_1$.  The original adjacent coefficient
$\epsilon=\det(q,r,u)=\Delta u_1$ shows that $u_1$ is a unit of $B$.
Write $u=a_1\times b_1$, where $b_1$ is the following covector proxy.
All decoration and proxy coordinates in this frame belong to $B$.
The root at the beginning of the black run recovers $Hp,Hq$ by
\eqref{old-first-two}, using the fixed proxy $r\times u$ and the
coefficient $\epsilon$.  In particular $Cp,Cq$ are known.

The proper long-collar bipod $X=a_1Cr$ belongs to $\A$.
The root $b_1\partial_{a_1}$ fixes $r,C,b_1,u$, and its maximal
degree-one derivative gives $Y=b_1Cr\in\A$.  Put
\[
 a=a_m,\qquad t=a(Cp),\quad\beta=a(Cq),\quad Z=a(Cr).
\]
The element $t$ is an original coefficient unit; $\beta,Z$ are
distinct-endpoint long-collar bipods.  Retaining $(p,r,a)$ gives an
ordinary coefficient of that smaller algebra, whose image
\[
 \mu_{pr}=\det(p,r,a\times C(p\times r))
\]
belongs to $\A$ by \cite[Theorem~18]{FPsurface}.  The triple-product
identity is
\[
 a\times C(p\times r)=ZCp-tCr,
 \qquad\mu_{pr}=\Delta(tC_{23}-ZC_{21}).
\]
Thus
\begin{equation}\label{old-three-c23}
 C_{23}=(\mu_{pr}/\Delta+ZC_{21})/t\in B.
\end{equation}
The three rows $a_1,b_1,e_2^T$ have determinant $\Delta u_2$ in
$F$ coordinates.  Their values on $Cr$ are $X,Y,C_{23}$.
Hence $C$ is generated on the $u_2$-open.

We construct a complementary open with controlled coefficients.
Merge $p,q$ into the native covector $b_0=p\times q$, using the
actual cluster-subalgebra map of \cite[Theorem~19]{FPsurface}.
The new signature
\[
 b_0,r,a_1,v_1,\ldots,a_m
\]
has a unique white run of length two across the cut.  The tail proxies
are unchanged: they use the same terminal covector $C(p\times q)$.
The covector proxy at $r$ is $r\times u$, and the vector proxy at the
new white root is
\begin{equation}\label{old-three-merge-vector}
 u_{b_0}=b_0\times(r\times u)=\Delta(u_3r-u).
\end{equation}
All coefficients of the merged signature are original units except
possibly
\[
 \kappa=a_m(Cu_{b_0}).
\]
Indeed its adjacent coefficients are $b_0(r)=\Delta$, $a_1(r)$, the
unchanged internal pairings, and this last white--white coefficient.
Using \eqref{old-three-merge-vector} and $a_mC=(t,\beta,Z)$ gives the
exact cancellation
\begin{equation}\label{old-three-kappa}
 \kappa=-\Delta(u_1t+u_2\beta),\qquad
 1=-\frac{\kappa}{\Delta u_1t}
       -\frac{u_2\beta}{u_1t}.
\end{equation}
This proves $(u_2,\kappa)=B$ before the third column is known.

On the $\kappa$-open, use the consecutive covector frame of the
merged white run.  In the original $F$ gauge its rows are
\[
 K=(a_mC\,;\,b_0\,;\,r\times u),\qquad
 \det K=\Delta\kappa.
\]
Its entries are known in $B$: the first row is $(t,\beta,Z)$ and the
other two are known proxies.  The length-two white-run result puts
$KHK^{-1}$ in $B[\kappa^{-1}]$ for each generating holonomy $H$,
because these entries are invariant rational functions of the merged
data and have only merged frozen denominators.  Returning by the known
matrix $K$ puts $H$ in $\operatorname{Mat}_3(B[\kappa^{-1}])$.
In particular $C$ is generated there.  The $u_2$-open and
\eqref{old-three-kappa} now give $C\in\SL_3(B)$.

Set $N=C^{-1}$ and $\eta_r=\det(r,Cp,Cq)$.  The cofactor identity
$N_{33}=\eta_r/\Delta$ and $(NC)_{33}=1$ give
\[
 (\eta_r,N_{31},N_{32})=B.
\]
On $\eta_r\ne0$ the frame $(r,Cp,Cq)$ is known and invertible, and the
later-frame strip construction gives $Hr$.  On each $N_{3j}$-open,
\eqref{old-general-twist} gives that column from the first two columns
of $H$ and its actual boundary twist.  The cover therefore recovers
every $H$ in $B$.  Equation \eqref{old-gauge} proves $R_D=B$.
The unique white run of length three is proved in $V^*$: the merge is
the native white--white merge, the rows become columns, and all
triangular probes are the original upper triangles.  The displayed
identities and the two coefficient units are unchanged in the dual
representation, so the same argument recovers $C^{-T},H^{-T}$ in the
original algebra and hence $C,H$.

\subsection{Two marked points on one boundary}\label{old-two-points}

The only nonalternating two-root signatures are $BB$ and $WW$.
Take $BB$ first, with native vectors $p,q$ and actual boundary matrix
$C$.  The lifted order is $p,q,Cp,Cq$.  Cut off the contractible ear
$(p,q,Cp)$ along the boundary-parallel $p$-to-$p$ arc; the two $p$
corners are distinct incidences.  Set
\[
 \delta=\det(p,q,Cp),\quad s=\det(q,Cp,Cq),\quad
 \ell=\det(p,Cp,Cq).
\]
The original coefficients are $\delta,s$.  The nonzero ear special
functions factor through $\delta,s,\ell$, with lower triangle
$\delta$.  The complement has endpoints only at $p$, whose proxies
are $p,p\times q$ and their transports.  The actual locally nilpotent
root $E=p\partial_q$ fixes those proxies, fixes $\delta,\ell$, and
satisfies $E(s)=\ell$.

The function $\ell$ is a single mutable special factor.  Indeed every
nonconstant special invariant on an all-black boundary has native
degree divisible by $3$, by the action of the center of $\SL_3$, and
therefore has degree at least $3$.  The degree of $\ell$ is $3$, so it
cannot split into two nonconstant special factors.  It is distinct from
$s$ by its $q$-degree, and from $\delta$ as a polynomial function.
For an explicit witness take $C=\operatorname{diag}(1,2,1/2)$ and
$p=(1,1,1)^T$.  For $q=e_1,e_2$ respectively one obtains
$(\delta,\ell)=(3/2,-3/2),(-1/2,1)$, so $\ell$ is nonzero and
is not a constant multiple of $\delta$.  This $C$ is an actual
$\SL_3$ commutator: if $P$ cyclically permutes $e_1,e_2,e_3$, then
$C=[2^{-1/3}\operatorname{diag}(1,2,1),P]$.
The original seed and irreducibility theorem consequently makes it a
mutable variable.  We have an actual seed with $E=\ell\partial_s$.
The cyclic ear $(q,Cp,Cq)$ gives the other actual root
\[
 E'=(C^{-1}q)\partial_p,\qquad
 E'(\delta)=\ell_2=\det(q,Cp,C^{-1}q),\qquad E'(s)=0.
\]
The same degree argument makes $\ell_2$ a mutable variable.  Its
outside proxies $q,q\times Cp$ are fixed.

We verify the polynomial-coefficient Laurent condition needed in
Lemma~\ref{old-binomial}.  For any $f\in\R$, local nilpotence of $E$
and the rational-coordinate formula $E=\ell\partial_s$ imply that
$f$ is polynomial in $s$ over the field of the other coordinates:
a rational function with a finite pole cannot have a terminating
derivative sequence in characteristic zero.  Thus its formal
$s$-valuation is nonnegative.  The other ear proves the same assertion
for $\delta$.  The formal-valuation invariance in the proof of
Lemma~\ref{old-slice}, together with the published full Laurent
inclusion $\R\subset U_{\mathrm{ext}}$, now shows that every Laurent
expansion of $f$ has nonnegative exponents of both original frozen
variables.  Thus $\R$ is contained in the polynomial-coefficient
upper algebra here.

Use $F=(p,q,Cp)$.  Its determinant is $\delta$, and in its coordinates
\begin{equation}\label{old-two-c}
 C=\begin{pmatrix}0&a&d\\0&b&e\\1&c&f\end{pmatrix},\qquad
 ae-bd=1,\quad a=s/\delta,\quad b=-\ell/\delta.
\end{equation}
Write $K=dc-af=\ell_2/\delta$.  Deleting $q$ gives an ordinary
cluster-subalgebra embedding from the one-black-root surface, by
\cite[Theorem~18]{FPsurface}.  Its coefficient
\[
 \Delta_p=\det(p,Cp,C^2p)=-\delta e
\]
is therefore an ordinary cluster monomial in the present algebra.
This uses only the already constructed one-root cluster structure,
not its localized equality.  The regular polynomial identity is
\begin{equation}\label{old-two-binomial}
 \ell\,\det(q,Cp,C^2p)=\delta^2+s\Delta_p.
\end{equation}

The $s$--$\ell$ entry in the adapted seed is necessarily nonzero.
If it were zero, the row-support assertion of Lemma~\ref{old-slice}
would make the entire $s$-row zero.  The actual exchange polynomial
$P$ at $\ell$ would be independent of $s$.  Since
$E(\Delta_p)=0$, the function $\Delta_p$ is also independent of $s$,
both before and after this mutation.  The $s$-constant coefficient of
the regular quotient in \eqref{old-two-binomial}, in the mutated
seed, would be $\delta^2\ell'/P$.  Laurentness forces $P$ to divide
the Laurent monomial $\delta^2\ell'$.  This is impossible for a
nonunit exchange binomial.  The only unit case is the isolated exchange
$\ell\ell'=2$, also impossible because $\ell$ is a nonunit of the
invariant ring while both variables belong to that ring.  The entry
is therefore active.

Apply Lemma~\ref{old-binomial} with $z=\Delta_p$, $d_0=\delta$,
$k=2$, and the native $q$-degree.  This degree is nonnegative on the
ordinary algebra, is zero on $\Delta_p$, and is positive on
$\ell,s,\delta$.  All its assumptions have just been verified.
Thus $\det(q,Cp,C^2p)=\delta d$ belongs to $\A$, and $d\in B$.
Also $e=-\Delta_p/\delta\in B$.

For the cyclic frame $P_0=(q,Cp,Cq)$ the transition is
\[
 F^{-1}P_0=\begin{pmatrix}0&0&a\\1&0&b\\0&1&c\end{pmatrix},
 \qquad\det(F^{-1}P_0)=a.
\]
The entries of $C$ in this frame satisfy
\[
 a'=a^{-1},\quad b'=-K/a,\quad c'=d/a,\quad d'=c/a,
 \quad e'=a-cK/a,\quad f'=b+cd/a.
\]
Apply the same cyclic argument using the coefficient of the surface
obtained by deleting $p$.  It gives $sd'=\delta c\in\A$.
Thus $c\in B$, and finally $f=(dc-K)/a\in B$.  All entries of $C$
have been recovered using only the two original units $\delta,s$.

We finish by specifying the actual arc probes for an arbitrary free
handle generator.  Give it the positive port orientation.  Move its
returning germ from $p$ to $q$ along an inner collar track, then move
its outgoing germ along a second track nearer the boundary.  At the
new root the port order is unchanged.  Before a second slide, shrink
the collar so that the old horizontal tracks lie outside it and only
the two endpoint germs enter it.  This permits the next slide from
$q$ to the lift $Cp$, again over a proper interval, with no crossing.
All these curves are simple.  In the common trivialization along
$p,q,Cp,Cq$ they measure the same $H$; when brought from the lift $Cp$
to physical $p$, the matrix is $C^{-1}HC$.  An actual boundary Dehn
twist realizes this conjugation and preserves the ports.

The first column is obtained from
\[
 P_1=\det(q,Cp,Hp),\quad P_2=\det(p,Cp,Hp),\quad
 P_3=\det(p,q,Hp),\qquad
 [Hp]_F=\delta^{-1}(P_1,-P_2,P_3)^T.
\]
Here $P_3$ is the original based $p$-bipod, $P_1$ is the bipod after
the first endpoint slide, and $P_2$ is the based $p$-bipod from the
one-root source after deleting $q$.  Each is an ordinary cluster
monomial by the actual special construction or deletion embedding.
In the next frame the three probes
\[
 Q_1=\det(Cp,Cq,Hq),\quad Q_2=\det(q,Cq,Hq),\quad
 Q_3=\det(q,Cp,Hq)
\]
are, respectively, the endpoint-slid bipod, the one-root source
bipod after deleting $p$, and the original based $q$-bipod.  Hence
\[
 [Hq]_F=(F^{-1}P_0)(Q_1,-Q_2,Q_3)^T/s\in B^3.
\]
For the simple twisted matrix $T=C^{-1}HC$, its already recovered
first column yields $H(Cp)=C(Tp)$.  Thus the complete $H$ is in
$\SL_3(B)$.  The determinant-one gauge \eqref{old-gauge} recovers
all invariants with only $\delta,s$ inverted and proves $R_D=B$.

For $WW$, regard the two native covectors as vectors in $V^*$ and use
inverse-transpose transport.  The two repeated ears have exposed
white--white sides; their upper triangles are the original special
bipods.  Their degree-three factor argument, actual locally nilpotent
roots, deletion bipods, and regular identity
\eqref{old-two-binomial} therefore all lie in the original $WW$
algebra.  The same polynomial-coefficient valuation argument applies.
It recovers every inverse-transpose holonomy matrix, and then its
adjugate transpose recovers the original matrix.  This establishes
the second two-root signature without using Conjecture~25.

\subsection{Exhaustion of the signatures}\label{old-exhaustion}

\begin{proposition}\label{old-generation}
For every admissible surface other than a positive-genus surface with
one boundary component and one marked point,
\[
 \A[\mathcal D^{-1}]=\R[\mathcal D^{-1}].
\]
\end{proposition}
\begin{proof}
For a disk with at least five roots the ordinary equality $\A=\R$ is
\cite[Theorem~8.1]{FPdisk}.  The small admissible disk cases have the
polynomial, rank-zero conventions described in the preliminaries.
Surfaces with at least two boundary
components are covered by \eqref{old-multiple-conclusion}.
For one boundary and positive genus, monochromatic signatures with at
least three roots are covered by Section~\ref{old-monochromatic}, and
the two-root cases by Section~\ref{old-two-points}.

Consider a mixed cyclic word with at least three roots.  If it has two
vertex-disjoint equal-color edges, Section~\ref{old-two-edges}
applies.  Otherwise all its equal-color edges lie in a single run:
edges in different runs are disjoint.  This run has length at most
three, because a run of length four has disjoint first and third
edges.  Its length is at least two, since the word is nonalternating.
All other runs have length one.  These are exactly the length-two and
length-three alternating-tail families, in one of the two colors,
proved in Sections~\ref{old-run-two} and \ref{old-run-three}.
This exhausts every asserted case.
\end{proof}
\section{One boundary component with one marked point}
\label{one-section}

We treat the case of a surface of genus $g\geq1$ with one boundary
component and one marked point.  The only coefficient is a cyclic
determinant.  The proof uses both choices of boundary proxy from
Theorem~\ref{sym-direction}.  Its main ingredient is a generation
statement that does not involve cluster algebras.

Let $W$ be a three-dimensional complex volume space, and set
\begin{equation}\label{one-space}
 X=\SL(W)^{2g}\times W,\qquad
 H=\prod_{i=1}^{g}[A_i,B_i],\qquad
 \Delta=\det(p,Hp,H^2p).
\end{equation}
Here $p\in W$ and $A_i,B_i$ are independent coordinates on $X$,
representing a standard system of based generators of the fundamental
group.  In particular $H$ is the actual boundary word, not an additional
independent matrix.  Put
\[
 R=\C[X]^{\SL(W)}[\Delta^{-1}],\qquad t=\tr H,\qquad u=\tr H^{-1}.
\]
An oriented simple based arc has its interior in the interior of the
surface and its ends at the marked point, with distinct ports there.
A word denoting such an arc will also denote its holonomy.

\begin{theorem}\label{one-ring}
Suppose that a complex subalgebra $B\subset R$ contains $\Delta^{\pm1}$
and, for every nonseparating simple based arc in both directions,
contains
\begin{equation}\label{one-probes}
 b_+(M)=\det(p,Hp,Mp),\qquad b_-(M)=\det(p,H^{-1}p,Mp).
\end{equation}
Then $B=R$.
\end{theorem}

No finite generation or normality assumption on $B$ is made.  We first
establish the topological operations used in the proof.  Products of
words are taken in the order displayed in~\eqref{one-space}.

\subsection{Ports, complementary arcs, and twists}

Replace a small half-disc at the marked point by its inner semicircle.
The two ends of an arc become distinct ports on a small boundary
interval.  Order this interval by the boundary orientation used to
read $H$.  Call the direction from its first port to its second port
\emph{compatible}.  This selects one direction of each unoriented arc
and is preserved by homeomorphisms fixing the boundary pointwise.

\begin{lemma}\label{one-pants}
If $M$ is a compatible nonseparating simple based arc, then $M^{-1}H$
is another such arc.  Every boundary conjugate $H^{-k}MH^k$,
$k\in\mathbb Z$, is also compatible and nonseparating.  There is a free
generating system of $2g$ compatible nonseparating based arcs.
\end{lemma}

\begin{proof}
The regular neighborhood of the boundary and a narrow band along $M$
is a pair of pants.  Its ribbon spine has half-edge order
$(h^+,m^+,m^-,h^-)$.  If $\sigma$ is this cyclic order and $\iota$
exchanges the two ends of an edge, the boundary cycles of $\sigma\iota$
are
\[
 (h^+),\qquad (m^-),\qquad (m^+,h^-).
\]
They read $H$, $M^{-1}$, and $MH^{-1}$.  Traverse each inner boundary
in the opposite direction.  Use two disjoint sides of a narrow channel
from the old boundary interval to that inner boundary, and omit a small
joining interval of the inner boundary.  This gives embedded based
arcs $M$ and $K_0=HM^{-1}$.  The two channel sides are distinct; there
is no overlapping out-and-back path.  The ribbon order shows that both
directions run from the first port to the second port.

A Dehn twist in a collar of the old boundary, with the appropriate sign,
acts on based words by conjugation by $H^{-1}$.  It changes $K_0$ into
\[
 K=H^{-1}K_0H=M^{-1}H.
\]
This proves simplicity and compatibility.  Since the unique boundary
has zero homology class, $[K]=-[M]\ne0$.  Here a nonseparating arc has
nonzero homology because it admits a closed dual curve of intersection
number one.  A separating simple based arc
has zero homology class, so $K$ is nonseparating.  Boundary twists give
the assertion about all conjugates.

For the last assertion, a standard rose spine has successive
half-edge blocks
\[
 (A_i^+,B_i^-,A_i^-,B_i^+),\qquad 1\leq i\leq g.
\]
The boundary permutation reads $A_i^+,B_i^+,A_i^-,B_i^-$ and proceeds
to the next block.  It therefore gives $\prod_i[A_i,B_i]$, while the
first-port directions of its free arcs are $A_i$ and $B_i^{-1}$.
\end{proof}

\begin{lemma}\label{one-twist}
For every compatible nonseparating arc $M$ there exist compatible
nonseparating arcs $N,K$, with $K=N^{-1}H$, for which
\begin{equation}\label{one-four-products}
 NM,\quad NM^2,\quad MK,\quad M^2K
\end{equation}
are compatible nonseparating simple arcs.
\end{lemma}

\begin{proof}
Homeomorphisms fixing the boundary pointwise act transitively on
nonseparating arcs between two individually fixed points of the same
boundary.  This is the vertex case of
\cite[Proposition~2.2(1)]{Wahl}.  To recall its relevant proof, cutting
along such an arc gives a connected surface of genus $g-1$ with two
boundary components.  Retain the labels on the two cut copies and the
old boundary intervals.  The classification of oriented surfaces gives
a homeomorphism of two such cut surfaces preserving these labels.
Boundary collars make it pointwise fixed on the old boundary intervals.
It glues to the required homeomorphism; fixing the two endpoints
individually retains their order.

Apply this fact to separated ports and then collapse the small
interval.  A compatible nonseparating arc can consequently be the first
arc in an actual standard handle system with its based ports retained.
For
\[
 A=HMH^{-1}
\]
choose such a system, writing $H=[A,B_0]J$.  Its arcs $A$ and
$B_0^{-1}$ are compatible.  The Dehn twist $T$ about the $A$ core,
supported in this handle, has the based action
\begin{equation}\label{one-nielsen}
 T(A)=A,\qquad T(B_0)=B_0A,\qquad T(J)=J,\qquad T(H)=H.
\end{equation}
The multiplication side can be read after cutting along the $A$ core:
the $B_0$ strand crosses the cut once and the indicated twist inserts
$A$ on its terminal side.  The boundary identity is also checked
directly by $[A,B_0A]=[A,B_0]$.

Set
\[
 N=B_0H,\qquad K=H^{-1}B_0^{-1}H=N^{-1}H.
\]
The first is the complementary arc to $B_0^{-1}$ from
Lemma~\ref{one-pants}; the second is a boundary conjugate of
$B_0^{-1}$.  Since $M=H^{-1}AH$, equation~\eqref{one-nielsen} gives
\[
 T(M)=M,\qquad T(N)=NM,\qquad T(K)=M^{-1}K.
\]
Hence $NM^j=T^j(N)$ and $M^jK=T^{-j}(K)$ are actual compatible
nonseparating arcs for all integers $j$.  Take $j=1,2$.
\end{proof}

\subsection{Recovering matrices up to the boundary traces}

We now assume the hypotheses of Theorem~\ref{one-ring}.  The cyclic
frame $F=(p,Hp,H^2p)$ is invertible in $R$.  Cayley--Hamilton gives
\begin{equation}\label{one-companion}
 C=F^{-1}HF=
 \begin{pmatrix}0&0&1\\1&0&-u\\0&1&t\end{pmatrix},
 \qquad
 C^{-1}=\begin{pmatrix}u&1&0\\-t&0&1\\1&0&0\end{pmatrix}.
\end{equation}
Write $N_M=F^{-1}MF$.  Superscript $\mathsf T$ denotes transpose, and
$e_1,e_2,e_3$ are the coordinate vectors in the cyclic frame.

\begin{lemma}\label{one-reconstruct}
For every compatible nonseparating arc $M$,
\begin{equation}\label{one-nine}
 N_M=
 \begin{pmatrix}
 X_M&a_M&b_M\\
 Y_M-tc_M&P_M-ua_M&E_M-ub_M\\
 c_M&d_M&Q_M-uc_M+td_M
 \end{pmatrix},
\end{equation}
where all nine named coefficients belong to $B$.  The same assertion
holds for every integer boundary conjugate of $M$.
\end{lemma}

\begin{proof}
For every integer $k$, Lemma~\ref{one-pants} and the hypotheses give
\[
 f_k=\Delta^{-1}b_+(H^{-k}MH^k)\in B,\qquad
 g_k=\Delta^{-1}b_-(H^{-k}MH^k)\in B.
\]
Determinant invariance gives
$p\times H^{-1}p=-(p\times Hp)H$.  Thus, with $N=N_M$,
\begin{equation}\label{one-observations}
 f_k=e_3^{\mathsf T}C^{-k}NC^ke_1,\qquad
 g_k=-e_3^{\mathsf T}C^{1-k}NC^ke_1.
\end{equation}
The matrices in~\eqref{one-companion} give
\begin{align}
 f_0&=N_{31},& f_1&=N_{12},&
 -g_1&=N_{32},&-g_2&=N_{13},\label{one-six-a}\\
 -g_0&=N_{21}+tN_{31},&&
 f_2=N_{23}+uN_{13}.&&\label{one-six-b}
\end{align}
These determine $c_M,a_M,d_M,b_M,Y_M,E_M$ in $B$.

The complementary arc $K=M^{-1}H$ is simple and nonseparating.
The probe hypothesis applies to its reverse as well, and
\[
 (N_K^{-1})_{31}=(C^{-1}N)_{31}=N_{11}.
\]
Hence $X_M=N_{11}\in B$.  Apply this argument to $H^{-1}MH$ and
$HMH^{-1}$.  Their $(1,1)$ entries are
\[
 (C^{-1}NC)_{11}=N_{22}+uN_{12},\qquad
 (CNC^{-1})_{11}=N_{33}+uN_{31}-tN_{32}.
\]
They give $P_M,Q_M$.  Boundary twisting preserves all the hypotheses,
so the same argument applies to every conjugate.
\end{proof}

\begin{lemma}\label{one-whole-ring}
One has $R=B[t,u]$.
\end{lemma}

\begin{proof}
Choose the compatible free arcs of Lemma~\ref{one-pants}, with cyclic
matrices $N_1,\ldots,N_{2g}$.  We show that their entries and
$\Delta^{\pm1}$ generate the entire invariant ring.

Put $D_\Delta=\diag(1,1,\Delta)$.  Let $Y$ be the affine variety with
coordinates $N_1,\ldots,N_{2g}\in\SL(W)$ and $\Delta\in\C^*$,
subject to the equations that the boundary word $C$ in these matrices
satisfies $Ce_1=e_2$ and $Ce_2=e_3$.  These are polynomial equations,
since inverses of determinant-one matrices are adjugates.  There is
an explicit regular isomorphism
\begin{equation}\label{one-slice}
 X_\Delta\longrightarrow\SL(W)\times Y,\qquad
 (M_i,p)\longmapsto
 \bigl(FD_\Delta^{-1},(F^{-1}M_iF)_i,\Delta\bigr).
\end{equation}
Here $M_i$ denotes the compatible free system, obtained by inverting
selected $B_i$ in~\eqref{one-space}.  The inverse is
\begin{equation}\label{one-slice-inverse}
 (G,(N_i),\Delta)\longmapsto
 \bigl((GD_\Delta N_iD_\Delta^{-1}G^{-1})_i,\ Ge_1\bigr).
\end{equation}
Indeed, the reconstructed boundary takes $Ge_1$ to $Ge_2$ and then to
$\Delta Ge_3$.  Its cyclic frame is $GD_\Delta$ and its cyclic
determinant is $\Delta$, verifying both inverse identities.  The group
$\SL(W)$ acts only by left multiplication on the first factor of
\eqref{one-slice}.  Therefore $R=\C[Y]$ is generated by the stated
coordinates.  In particular it is a finitely generated complex
algebra, and every complex point is represented by actual matrices
and a cyclic vector.  Lemma~\ref{one-reconstruct} puts all its
generators in $B[t,u]$; the reverse inclusion is immediate.
\end{proof}

\subsection{Integrality from bounded boundary conjugation}

We prove integrality before descending any unit ideal from $R$ to $B$.
The argument includes valuations of arbitrary rank.

\begin{lemma}\label{one-rank-one}
Let $K$ be a field with a rank-one valuation.  Let
$G=\langle N_1,\ldots,N_r\rangle\subset\SL_3(K)$ and $C\in[G,G]$.
Suppose, for each $i$, that all entries of $C^{-k}N_iC^k$ have
valuations bounded below independently of $k\in\mathbb Z$.  Then all
eigenvalues of $C$ have valuation zero.  In particular $\tr C$ and
$\tr C^{-1}$ have nonnegative valuation.
\end{lemma}

\begin{proof}
Extend the valuation to a finite splitting field of $C$ and choose a
fixed Jordan basis.  The valuation is still rank one, and the fixed
change of basis changes the lower bound by at most a constant.  If
$C$ is diagonalizable, the $(a,b)$ entry of a conjugate is
\[
 (\lambda_b/\lambda_a)^k(N_i)_{ab}.
\]
When $v(\lambda_a)\ne v(\lambda_b)$, one direction
$k\longrightarrow\pm\infty$ violates the lower bound unless
$(N_i)_{ab}=0$.  Thus each generator preserves the decomposition by
eigenvalue valuation.

In dimension three the only additional case with different valuations
is a Jordan block of size two for $\lambda$ and a third eigenvalue
$\zeta$ of different valuation.  Write
\[
 C=\begin{pmatrix}\lambda&1&0\\0&\lambda&0\\0&0&\zeta\end{pmatrix},
 \qquad
 C^k=\begin{pmatrix}
 \lambda^k&k\lambda^{k-1}&0\\0&\lambda^k&0\\0&0&\zeta^k
 \end{pmatrix}.
\]
The four entries between the two blocks of $C^{-k}NC^k$ are
\begin{align*}
 (23)&=(\zeta/\lambda)^kN_{23},&
 (13)&=(\zeta/\lambda)^k(N_{13}-kN_{23}/\lambda),\\
 (31)&=(\lambda/\zeta)^kN_{31},&
 (32)&=(\lambda/\zeta)^k(N_{32}+kN_{31}/\lambda).
\end{align*}
The $(2,3)$ and $(3,1)$ entries force $N_{23}=N_{31}=0$; the other
two then force $N_{13}=N_{32}=0$.  No asymptotic cancellation claim
is needed.  If all eigenvalues have the same valuation, including a
single Jordan block of size three, that valuation is zero because
$\det C=1$.

Each generator therefore preserves every constant-valuation block
$W_s$.  On it, $L\mapsto\det(L|_{W_s})$ is a character of $G$, so it
takes $C\in[G,G]$ to $1$.  If $\dim W_s=d_s$, taking valuations gives
$d_ss=0$, hence $s=0$.  The trace assertions follow by summing the
eigenvalues and their inverses.
\end{proof}

\begin{lemma}\label{one-integral}
The elements $t,u$ are integral over $B$.  Thus $R$ is finite and
integral over $B$.
\end{lemma}

\begin{proof}
Let $v:\Frac(R)^*\to\Gamma$ be any valuation whose ring contains $B$.
If a trace vanishes, omit it from a maximum involving its value.
Suppose that one trace has negative value, and put
\[
 m=\max\{0,-v(t),-v(u)\}>0.
\]
For every compatible free generator $N_i$ and all $k\in\mathbb Z$,
formula~\eqref{one-nine} holds for $C^{-k}N_iC^k$, with every named
coefficient in $B$.  Consequently
\begin{equation}\label{one-uniform-bound}
 v\bigl((C^{-k}N_iC^k)_{ab}\bigr)\geq-m
 \qquad(i,k,a,b).
\end{equation}
The same bound works for all $k$, although the coefficients vary.

Let
\[
 \Gamma_m=\{\gamma\in\Gamma:|\gamma|\leq nm
                              \text{ for some }n\geq1\}
\]
be the principal convex subgroup generated by $m$.  Coarsen $v$ by
$\Gamma/\Gamma_m$.  The conjugates in~\eqref{one-uniform-bound}
and the companion matrix $C$ have integral entries for this coarsened
valuation.  Their determinants are $1$, so their reductions are
invertible.  Reduction commutes with products, inverses, and
conjugation.  Denote the residue field by $K_0$ and reduction by a bar.
The original valuation induces a residual valuation $v_0$ on $K_0$
with values in $\Gamma_m$.  A nonzero residue of a representative of
coarse value zero has its original value.  Thus the reduced conjugates
still have the uniform lower bound $-m$.

At least one of $t,u$ has value $-m$.  It has coarse value zero,
survives reduction, and is the corresponding trace of $\overline C$
or $\overline C^{-1}$.  Its residual value is $-m$.  Now quotient by
the convex subgroup
\[
 \Gamma_{\mathrm{inf}}
 =\{\gamma\in\Gamma_m:n|\gamma|<m
                               \text{ for every }n\geq1\}.
\]
The quotient $\Gamma_m/\Gamma_{\mathrm{inf}}$ is nonzero and
Archimedean: every positive element outside the subgroup has a
multiple at least $m$, whereas every element of $\Gamma_m$ is bounded
by a multiple of $m$.  The image of $m$ is strictly positive.
Composing $v_0$ with this quotient gives a rank-one valuation on $K_0$.

The reduced generators and boundary still satisfy the commutator
relation, and their conjugates retain a uniform lower bound.
Lemma~\ref{one-rank-one} says that both reduced traces have
nonnegative value.  This contradicts the negative image of $-m$.
Hence every valuation ring of $\Frac(R)$ containing $B$ contains
$t$ and $u$.

We recall why the valuative criterion now applies without a
Noetherian hypothesis.  For any subring $B$ of a field $K$, its
integral closure in $K$ is the intersection of all valuation rings
of $K$ containing $B$.  Integral elements lie in these rings because
valuation rings are integrally closed.  Conversely, if $z$ is not
integral, then $z^{-1}$ is a nonunit of $B[z^{-1}]$: otherwise an
equation $1=\sum_{j\geq1}b_jz^{-j}$ gives a monic equation for $z$.
Choose a maximal ideal containing $z^{-1}$ and a valuation ring of
$K$ dominating the corresponding local ring.  In that valuation ring
$z^{-1}$ lies in the maximal ideal, so $z$ is absent.  This proves
the criterion, using the usual existence of a dominating valuation
ring.  It shows that $t,u$ are integral over $B$.  Finally
$R=B[t,u]$ makes the extension finite.
\end{proof}

\subsection{A local trace identity}

For a compatible arc $L$, keep the notation of~\eqref{one-nine}; thus
$c_L=(N_L)_{31}=\Delta^{-1}b_+(L)\in B$.
Multiplying the third row of one reconstruction matrix by the first
column of another gives
\begin{equation}\label{one-product31}
 c_{L_1L_2}
 =c_{L_1}X_{L_2}+d_{L_1}Y_{L_2}+Q_{L_1}c_{L_2}
                       -u c_{L_1}c_{L_2}.
\end{equation}
The terms involving $t$ cancel.  If the product is an actual
nonseparating simple arc, its coefficient on the left belongs to $B$.

\begin{lemma}\label{one-local-trace}
For every compatible nonseparating arc $M$, one has
$u\in B[c_M^{-1}]$.
\end{lemma}

\begin{proof}
Take $N,K$ from Lemma~\ref{one-twist}.  Apply
\eqref{one-product31} to
\[
 (N,M),\qquad (NM,M),\qquad (M,K),\qquad (M,MK).
\]
All factors and products are compatible nonseparating simple arcs.
It follows that
\begin{equation}\label{one-four-multipliers}
 u c_Mc_N,\quad u c_Mc_{NM},\quad
 u c_Mc_K,\quad u c_Mc_{MK}\quad\text{belong to }B.
\end{equation}

The four functions $c_N,c_{NM},c_K,c_{MK}$ have no common zero in
$\Spec R[c_M^{-1}]$.  Indeed, the explicit slice~\eqref{one-slice}
represents every complex point by actual holonomies and a cyclic
vector $p$.  At such a point put
\[
 q=Hp,\qquad \alpha=\Delta^{-1}(p\times Hp),\qquad
 U=\ker\alpha=\operatorname{span}(p,q),\qquad
 V_0=\operatorname{span}(p,Mp).
\]
Both spaces are planes, since $\Delta\ne0$ and
$\alpha(Mp)=c_M\ne0$.  If $c_N=c_{NM}=0$, the independent vectors
$Np,NMp$ lie in $U$, so $NV_0=U$.  Consequently
\[
 w=N^{-1}q\in V_0\setminus\{0\}.
\]
Since $K=N^{-1}H$, the other two vanishings say
$\alpha(w)=\alpha(Mw)=0$.  On the basis $(p,Mp)$ of $V_0$, the forms
$\alpha,\alpha M$ have matrix
\[
 \begin{pmatrix}0&c_M\\c_M&\alpha(M^2p)\end{pmatrix}.
\]
Its determinant is $-c_M^2\ne0$, contradicting $w\ne0$.

The ring $R[c_M^{-1}]$ is a finitely generated complex algebra.
The Nullstellensatz gives
\[
 (c_N,c_{NM},c_K,c_{MK})R[c_M^{-1}]=R[c_M^{-1}].
\]
By Lemma~\ref{one-integral}, this ring is integral over
$B[c_M^{-1}]$.  Lying-over therefore gives
\begin{equation}\label{one-local-unit}
 (c_N,c_{NM},c_K,c_{MK})B[c_M^{-1}]=B[c_M^{-1}].
\end{equation}
A maximal ideal of the latter ring containing all four coefficients
would otherwise lift to a prime of the former containing them.
Multiply a linear combination giving $1$ in~\eqref{one-local-unit}
by $u$.  Equation~\eqref{one-four-multipliers}, after inverting $c_M$,
puts every summand in $B[c_M^{-1}]$, proving the lemma.
\end{proof}

\subsection{A finite cover by actual arc coefficients}

We now remove the temporary localizations in
Lemma~\ref{one-local-trace}.  Let $N_1,\ldots,N_{2g}$ be compatible
free generators in cyclic coordinates, and set $K_i=N_i^{-1}C$.
Form the following set of at most $36g$ elements of $B$:
\begin{equation}\label{one-cover-set}
 \mathcal C=\{
 (C^{-k}N_iC^k)_{31},\ (C^{-k}K_iC^k)_{31}:
                   1\leq i\leq2g,\ 0\leq k\leq8\}.
\end{equation}
Every element is the normalized probe of an actual compatible
nonseparating arc.

\begin{lemma}\label{one-cover}
The set $\mathcal C$ generates the unit ideal in $R$ and in $B$.
\end{lemma}

\begin{proof}
Suppose that its elements vanish at a complex point of $\Spec R$,
represented by matrices and a cyclic vector using~\eqref{one-slice}.
The linear operator
\[
 T:\operatorname{End}(W)\longrightarrow\operatorname{End}(W),
 \qquad T(L)=C^{-1}LC
\]
is invertible on a nine-dimensional space.  Its characteristic
polynomial is monic of degree nine with nonzero constant term.  Every
sequence $\ell(T^kL)$, for a linear form $\ell$, satisfies the
corresponding recurrence for all integers $k$.  Nine consecutive zero
terms force all terms to vanish, using the leading coefficient
forward and the nonzero constant coefficient backward.  Our
assumption consequently gives
\begin{equation}\label{one-all-zero}
 (C^{-k}N_iC^k)_{31}=(C^{-k}K_iC^k)_{31}=0
 \qquad(1\leq i\leq2g,\ k\in\mathbb Z).
\end{equation}

Set $p_j=C^je_1$ and $\ell_j=\C p_j$.  Every three consecutive
$p_j$ form a basis.  Fix $N=N_i$.  The first vanishing in
\eqref{one-all-zero} gives unique scalars $a_j,b_j$ with
\begin{equation}\label{one-line-expansion}
 Np_j=a_jp_j+b_jp_{j+1}.
\end{equation}
The second, using $K_i=N^{-1}C$, says
$N^{-1}p_{j+1}\in\operatorname{span}(p_j,p_{j+1})$, or equivalently
$p_{j+1}\in\operatorname{span}(Np_j,Np_{j+1})$.
Taking the determinant and substituting~\eqref{one-line-expansion}
gives
\[
 0=-a_jb_{j+1}\det(p_j,p_{j+1},p_{j+2}),\qquad
 a_jb_{j+1}=0\quad(j\in\mathbb Z).
\]
If some $a_j\ne0$, then $b_{j+1}=0$.  Invertibility of $N$ forces
$a_{j+1}\ne0$, and repetition gives $b_n=0$ for all $n\geq j+1$.
But $b_n=(C^{-n}NC^n)_{21}$ is another matrix-coefficient sequence
of the same invertible nine-dimensional operator.  Its zero right
tail forces its entire two-sided sequence to vanish.  Thus $N$ fixes
every line $\ell_j$.  If all $a_j=0$, invertibility forces every
$b_j\ne0$, and $N$ takes $\ell_j$ to $\ell_{j+1}$ for every $j$.
We have proved the uniform dichotomy
\begin{equation}\label{one-dichotomy}
 \text{$N$ fixes all $\ell_j$, or $N\ell_j=\ell_{j+1}$ for all $j$.}
\end{equation}
It holds at every spectral type of $C$, including nonsemisimple and
periodic configurations.

Let
\[
 D_0=\{L\in\GL(W):L\ell_j=\ell_j\text{ for every }j\in\mathbb Z\}.
\]
This is diagonal in the basis $(p_0,p_1,p_2)$, hence abelian.  It is
normalized by $C$, which shifts the lines.  By~\eqref{one-dichotomy},
each $N_i$ belongs to $D_0\cup CD_0$.  Their generated group $G$
lies in $\langle D_0,C\rangle$, whose quotient by $D_0$ is cyclic.
Therefore $[G,G]\subset D_0$.  The actual boundary relation gives
$C\in[G,G]$, but $C\notin D_0$ because
$C\ell_0=\ell_1\ne\ell_0$.  This contradiction rules out a common
zero.

The Nullstellensatz yields $(\mathcal C)R=R$.  Integrality and
lying-over yield $(\mathcal C)B=B$, exactly as in
\eqref{one-local-unit}.
\end{proof}

\begin{corollary}\label{one-trace-u}
One has $u\in B$.
\end{corollary}

\begin{proof}
Lemma~\ref{one-local-trace} applies to each coefficient in $\mathcal C$.
For every $c\in\mathcal C$, choose a power $c^{n_c}$ with
$c^{n_c}u\in B$.  These powers generate an ideal with the same radical
as $(\mathcal C)B=B$, so they themselves generate the unit ideal.
Multiply a $B$-linear combination giving $1$ by $u$.
\end{proof}

\subsection{Reading the boundary in the other direction}

\begin{proof}[Proof of Theorem~\ref{one-ring}]
To recover $t$, read the same surface with the opposite orientation,
so that $H'=H^{-1}$.  Keep the same subring $B\subset R$.  The new
cyclic determinant and traces are
\begin{equation}\label{one-reversal-data}
 \Delta'=\det(p,H^{-1}p,H^{-2}p)=-\Delta,\qquad
 t'=u,\qquad u'=t.
\end{equation}
For every actual nonseparating arc in either direction, the new probes
are $b'_+(M)=b_-(M)$ and $b'_-(M)=b_+(M)$; both already belong
to the same $B$.  The reversed interval order selects the opposite
compatible directions.  Lemmas~\ref{one-pants} and~\ref{one-twist}
apply with this order and with $H'$.  The boundary is still a product
of commutators of a genuine free system.

For an explicit frame check, Cayley--Hamilton gives
\begin{equation}\label{one-reverse-frame}
 F^{-1}(p,H^{-1}p,H^{-2}p)=
 \begin{pmatrix}1&u&u^2-t\\0&-t&1-tu\\0&1&u\end{pmatrix}.
\end{equation}
This matrix has determinant $-1$ and conjugates $C^{-1}$ to the
companion matrix with parameters $(u,t)$.  Hence the reconstruction,
local trace calculation, and finite cover give $u'=t\in B$.
Integrality of $R$ over $B$, needed for the unit-ideal descents, is
already proved.  Together with $u\in B$ and $R=B[t,u]$, this gives
$R=B$.

This change of boundary direction changes how the argument is read.
It does not assume that an orientation-reversing homeomorphism acts on
a cluster algebra: both families of ordinary functions were hypotheses
in the same subalgebra from the beginning.
\end{proof}

\subsection{Application to the native cluster algebra}

\begin{theorem}\label{one-generation}
For either color of a single marked point on the unique boundary of
a surface of genus $g\geq1$,
\[
 \A[\mathcal D^{-1}]=\R[\mathcal D^{-1}].
\]
\end{theorem}

\begin{proof}
First suppose the point is black, with native vector $p\in W$.
The sole original coefficient is
$\Delta=\det(p,Hp,H^2p)$, up to the fixed volume-order sign;
see \cite[Proposition~9]{FPsurface} and the explicit one-point
construction in \cite[Section~3.5]{FPpunctures}.  Put
$B=\A[\Delta^{-1}]$.

Every nonseparating simple based arc extends to an ideal triangulation.
Its bipod in the forward proxy construction is $b_+(M)$, with the
fixed tensor-order sign if needed, and is an actual special invariant
attached to that triangulation.  It has native degree three.
Every nonconstant special factor has a boundary leaf and hence positive native degree;
invariance under the center of $\SL_3$ makes that degree a positive
multiple of three.  Thus a nonzero such bipod cannot split into two
nonconstant special factors.  The special factorization and seed
theorem put it in the ordinary cluster algebra.

For clarity, its nonvanishing is a polynomial assertion that can be
checked uniformly.  Give the free fundamental group a faithful
Schottky representation in $\mathrm{PSL}_2(\C)$, lift its free
generators to $\SL_2(\C)$, and apply $\operatorname{Sym}^2$.
Such a representation is obtained from generators with disjoint
attracting and repelling discs by taking sufficiently high powers;
the ping-pong argument makes the group free.  The elements $1,H,M$
are distinct, as are $1,H^{-1},M$: a nonseparating $M$ has nonzero
homology class, whereas $[H]=0$.  Choose a point of $\mathbb P^1$
outside the finite fixed-point sets of the nontrivial pairwise
quotients of these elements.  Its three images are distinct.
Their Veronese images on a nonsingular conic in $\mathbb P(W)$
are not collinear, so the determinant of corresponding lifts is
nonzero.  Choosing $p$ on this conic proves the required
nonvanishing for both probes.

Apply the same reasoning to the reverse direction of every arc.
Theorem~\ref{sym-direction} identifies the reverse boundary-proxy
construction with the same cluster structure.  Its bipod is
\[
 (H^{-1}p\times p)(Mp)=-b_-(M).
\]
Consequently both probes belong to the same ordinary complex
algebra.  Theorem~\ref{one-ring} now gives
$B=\R[\Delta^{-1}]$.

For a white point, work instead in the volume space $W=V^*$ with
native vector equal to the original covector, and replace each
holonomy by $M^{-\mathsf T}$.  This is a group representation and
retains the actual commutator boundary relation.  The unique original
white coefficient is its cyclic determinant.  The actual white
bipods again have degree three, and their nonvanishing and special
factorization follow in that volume space by the same conic
argument.  The two boundary directions provided by
Theorem~\ref{sym-direction} place both probe families in this
original white algebra.  Theorem~\ref{one-ring} applies directly.
No color-complementation theorem is needed.
\end{proof}

\begin{remark}\label{one-nondegenerate}
The coefficient $\Delta$ is a nonzero nonconstant polynomial for every
$g\geq1$.  Choose distinct nonzero $\lambda_1,\lambda_2,\lambda_3$
with product $1$, a three-cycle permutation matrix $P$, and a diagonal
matrix $D\in\SL_3$ with
$[D,P]=\diag(\lambda_1,\lambda_2,\lambda_3)$.
The required ratios determine the diagonal entries of $D$ up to a
common scalar, which can be chosen to give determinant $1$.  Take
the first handle to be $(D,P)$, all other handles to be the identity,
and $p=(1,1,1)^{\mathsf T}$.  Then $\Delta$ is a nonzero Vandermonde
determinant.  It has degree three in $p$ and vanishes at $p=0$, so
is not a unit.  Representations with $\Delta=0$ are outside precisely
the original coefficient localization in the theorem.  No other
principal open remains in the final statement.
\end{remark}
\section{Completion of the localization theorem}\label{loc-completion}

Theorems~\ref{old-generation} and~\ref{one-generation} give
\begin{equation}\label{loc-ordinary}
 \A(S)[\mathcal D^{-1}]=\R(S)[\mathcal D^{-1}]
\end{equation}
in all admissible cases.  The elementary disk conventions were settled in
Section~\ref{pre-small}.  We finish by identifying the upper algebra; the
argument also records why no additional arc variable needs to be inverted
in the conclusion.

\begin{lemma}\label{loc-upper}
For every native surface cluster structure,
$\U_{\mathcal D}=\R(S)[\mathcal D^{-1}]$.
\end{lemma}
\begin{proof}
Write $R=\R(S)[\mathcal D^{-1}]$ and choose a triangulation seed
$(x_1,\ldots,x_n;\mathbf d)$.  Let $x_i'$ be its one-step exchange partner
at $i$.  Before localization, all $x_i,x_i'$ are irreducible special
invariants in the UFD $\R(S)$.  Distinct initial variables are nonassociate
because they are algebraically independent and the only units are constants.
Moreover $x_i'$ is not associate to $x_i$: otherwise
$x_ix_i'=M_i^++M_i^-$ would give an algebraic relation between the initial
coordinates.  None of these irreducibles becomes a unit after inverting
$\mathbf d$, since none is an associate of an original coefficient:
$x_i'$ and all original coefficients belong to the algebraically
independent coordinates of the $i$-adjacent seed.

Let $\mathfrak p$ be a height-one prime of $R$.  If no $x_i$ belongs to
$\mathfrak p$, the initial Laurent chart is contained in $R_{\mathfrak p}$.
If $x_i\in\mathfrak p$, unique factorization implies that no other $x_j$,
and no $x_i'$, belongs to $\mathfrak p$.  Thus the Laurent chart of the
$i$-adjacent seed is contained in $R_{\mathfrak p}$.  Every element of
$\U_{\mathcal D}$ belongs to all these finitely many charts and hence to
every $R_{\mathfrak p}$.  Normality gives
\[
 \U_{\mathcal D}\subseteq\bigcap_{\mathrm{ht}\mathfrak p=1}
 R_{\mathfrak p}=R.
\]
Conversely every invariant is Laurent in every seed by
\cite[Theorem~16]{FPsurface}, so $R\subseteq\U_{\mathcal D}$.
\end{proof}

Combining \eqref{loc-ordinary}, Lemma~\ref{loc-upper}, and the sandwich
\eqref{pre-upper-sandwich} proves Theorem~\ref{main-localization}.  Only
original coefficients are inverted in that equality.  All other local
inversions used during the proof were removed by the explicit unit-ideal
arguments.
\section{A six-flag forest counterexample}\label{bi-section}

An affine flag for $\SL_3$ is a pair $F=(v,\alpha)$ with
$v\ne0$, $\alpha\ne0$, and $\alpha(v)=0$.  Consider six such flags in a
disk, in cyclic order, and write
\begin{equation}\label{bi-inputs}
 a=\alpha_1,\quad x=v_2,\quad b=\alpha_3,\quad
 y=v_4,\quad c=\alpha_5,\quad z=v_6.
\end{equation}
No expression below uses the other half of any of these flags.  The six
inputs in \eqref{bi-inputs} vary independently on a dense open set: any
nonzero vector can be completed by a nonzero annihilating covector, and
conversely.  In particular the six incidence relations impose no extra
identity on these inputs.

Define
\begin{align}
 h={}&a(y)b(z)c(x)-a(y)b(x)c(z)
        -a(z)b(y)c(x)-a(x)b(z)c(y),\label{bi-h}\\
 d={}&\det(a,b,c),\qquad
 e=b(z)c(x)-b(x)c(z),\qquad Z=hde.\label{bi-Z}
\end{align}
We will prove that $Z$ satisfies Theorem~\ref{main-forest}.

\subsection{Membership and the two tensor diagrams}
Each pairing in \eqref{bi-h}--\eqref{bi-Z} joins different flags.  The
corresponding chord can be extended to a triangulation, in which the pairing
is a cluster or coefficient variable.  The covector tripod
$d=\det(\alpha_1,\alpha_3,\alpha_5)$ is also a cluster variable.  Indeed,
triangulate the hexagon with central triangle $(1,3,5)$.  If
$T=\det(v_1,v_3,v_5)$ and $q_{ij}=\alpha_i(v_j)$, its center exchange is
\[
 T d=q_{13}q_{35}q_{51}+q_{15}q_{31}q_{53}.
\]
The six side variables are distinct, so this is the ordinary center
mutation.  Thus $h,d,e,Z$ belong to the ordinary six-flag cluster algebra;
no equality with an invariant ring is being assumed.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.47\textwidth}\centering
\begin{tikzpicture}[x=0.041cm,y=0.041cm,line width=.5pt]
\tikzset{b/.style={circle,draw=black,fill=black,inner sep=0pt,minimum size=3.3pt},w/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=3.3pt}}
\coordinate (v0) at (47.84000,95.68500);
\coordinate (v1) at (-0.00101,128.64200);
\coordinate (v2) at (-47.84100,96.74800);
\coordinate (v3) at (47.84000,32.96100);
\coordinate (v4) at (-47.84100,32.96100);
\coordinate (v5) at (-0.00050,0.00400);
\coordinate (v6) at (9.56749,116.94750);
\coordinate (v7) at (-10.63200,116.94750);
\coordinate (v8) at (-0.00101,110.56900);
\coordinate (v9) at (-0.00050,102.06401);
\coordinate (v10) at (31.89299,32.96051);
\coordinate (v11) at (37.20900,42.52901);
\coordinate (v12) at (42.52450,53.16000);
\coordinate (v13) at (-31.89400,32.96051);
\coordinate (v14) at (-37.21000,43.59200);
\coordinate (v15) at (-42.52550,54.22299);
\coordinate (v16) at (26.57700,43.59201);
\coordinate (v17) at (31.89300,54.22301);
\coordinate (v18) at (-26.57901,42.52901);
\coordinate (v19) at (-31.89400,54.22301);
\coordinate (v20) at (-31.89400,102.06400);
\coordinate (v21) at (-42.52600,86.11701);
\coordinate (v22) at (31.89300,102.06400);
\coordinate (v23) at (42.52399,86.11701);
\coordinate (v24) at (31.89299,91.43251);
\coordinate (v25) at (-31.89400,91.43251);
\coordinate (v26) at (-21.26300,80.80103);
\coordinate (v27) at (21.26199,80.80103);
\coordinate (v28) at (21.26200,64.85400);
\coordinate (v29) at (-21.26300,64.85400);
\coordinate (v30) at (-0.00101,54.22301);
\coordinate (v31) at (-0.00050,38.27600);
\coordinate (v32) at (-0.00101,17.01401);
\draw (v0)--(v22);
\draw (v0)--(v23);
\draw (v1)--(v6);
\draw (v1)--(v7);
\draw (v2)--(v20);
\draw (v2)--(v21);
\draw (v3)--(v10);
\draw (v3)--(v11);
\draw (v3)--(v12);
\draw (v4)--(v13);
\draw (v4)--(v14);
\draw (v4)--(v15);
\draw (v5)--(v32);
\draw (v6)--(v8);
\draw (v6)--(v22);
\draw (v7)--(v8);
\draw (v7)--(v20);
\draw (v8)--(v9);
\draw (v9)--(v26);
\draw (v9)--(v27);
\draw (v10)--(v16);
\draw (v10)--(v32);
\draw (v11)--(v16);
\draw (v11)--(v17);
\draw (v12)--(v17);
\draw (v12)--(v23);
\draw (v13)--(v18);
\draw (v13)--(v32);
\draw (v14)--(v18);
\draw (v14)--(v19);
\draw (v15)--(v19);
\draw (v15)--(v21);
\draw (v16)--(v31);
\draw (v17)--(v28);
\draw (v18)--(v31);
\draw (v19)--(v29);
\draw (v20)--(v25);
\draw (v21)--(v25);
\draw (v22)--(v24);
\draw (v23)--(v24);
\draw (v24)--(v27);
\draw (v25)--(v26);
\draw (v26)--(v29);
\draw (v27)--(v28);
\draw (v28)--(v30);
\draw (v29)--(v30);
\draw (v30)--(v31);
\node[b] at (v0) {};
\node[anchor=west,inner sep=4pt,font=\small] at (v0) {$x=v_2$};
\node[w] at (v1) {};
\node[anchor=south,inner sep=4pt,font=\small] at (v1) {$a=\alpha_1$};
\node[b] at (v2) {};
\node[anchor=east,inner sep=4pt,font=\small] at (v2) {$z=v_6$};
\node[w] at (v3) {};
\node[anchor=west,inner sep=4pt,font=\small] at (v3) {$b=\alpha_3$};
\node[w] at (v4) {};
\node[anchor=east,inner sep=4pt,font=\small] at (v4) {$c=\alpha_5$};
\node[b] at (v5) {};
\node[anchor=north,inner sep=4pt,font=\small] at (v5) {$y=v_4$};
\node[b] at (v6) {};
\node[b] at (v7) {};
\node[w] at (v8) {};
\node[b] at (v9) {};
\node[b] at (v10) {};
\node[b] at (v11) {};
\node[b] at (v12) {};
\node[b] at (v13) {};
\node[b] at (v14) {};
\node[b] at (v15) {};
\node[w] at (v16) {};
\node[w] at (v17) {};
\node[w] at (v18) {};
\node[w] at (v19) {};
\node[w] at (v20) {};
\node[w] at (v21) {};
\node[w] at (v22) {};
\node[w] at (v23) {};
\node[b] at (v24) {};
\node[b] at (v25) {};
\node[w] at (v26) {};
\node[w] at (v27) {};
\node[b] at (v28) {};
\node[b] at (v29) {};
\node[w] at (v30) {};
\node[b] at (v31) {};
\node[w] at (v32) {};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.47\textwidth}\centering
\begin{tikzpicture}[scale=.77,line width=.55pt]
\tikzset{b/.style={circle,draw=black,fill=black,inner sep=0pt,minimum size=3.8pt},w/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=3.8pt}}
\coordinate (h0) at (90:1.3);
\coordinate (h1) at (30:1.3);
\coordinate (h2) at (-30:1.3);
\coordinate (h3) at (-90:1.3);
\coordinate (h4) at (-150:1.3);
\coordinate (h5) at (-210:1.3);
\draw (h0)--(h1);
\draw (h1)--(h2);
\draw (h2)--(h3);
\draw (h3)--(h4);
\draw (h4)--(h5);
\draw (h5)--(h0);
\coordinate (f0) at (90:2);
\draw (h0)--(f0);
\coordinate (l1) at (105:3);
\draw (f0)--(l1);\node[b] at (l1) {};\node[font=\small] at (105:3.3) {$1$};
\coordinate (l2) at (75:3);
\draw (f0)--(l2);\node[b] at (l2) {};\node[font=\small] at (75:3.3) {$2$};
\node[w] at (f0) {};
\node[b] at (h0) {};
\coordinate (l3) at (30:3);
\draw (h1)--(l3);\node[b] at (l3) {};\node[font=\small] at (30:3.3) {$3$};\node[w] at (h1) {};
\coordinate (f2) at (-30:2);
\draw (h2)--(f2);
\coordinate (l4) at (-15:3);
\draw (f2)--(l4);\node[b] at (l4) {};\node[font=\small] at (-15:3.3) {$4$};
\coordinate (l5) at (-45:3);
\draw (f2)--(l5);\node[b] at (l5) {};\node[font=\small] at (-45:3.3) {$5$};
\node[w] at (f2) {};
\node[b] at (h2) {};
\coordinate (l6) at (-90:3);
\draw (h3)--(l6);\node[b] at (l6) {};\node[font=\small] at (-90:3.3) {$6$};\node[w] at (h3) {};
\coordinate (f4) at (-150:2);
\draw (h4)--(f4);
\coordinate (l7) at (-135:3);
\draw (f4)--(l7);\node[b] at (l7) {};\node[font=\small] at (-135:3.3) {$7$};
\coordinate (l8) at (-165:3);
\draw (f4)--(l8);\node[b] at (l8) {};\node[font=\small] at (-165:3.3) {$8$};
\node[w] at (f4) {};
\node[b] at (h4) {};
\coordinate (l9) at (-210:3);
\draw (h5)--(l9);\node[b] at (l9) {};\node[font=\small] at (-210:3.3) {$9$};\node[w] at (h5) {};
\end{tikzpicture}
\end{minipage}
\caption{Left: the single biweb for $Z=hde$, obtained by reflecting the web
in \cite[Figure~26]{FPdisk} and assigning its six boundary points to the six
different flags.  Right: the single-cycle nine-vector web underlying the
prime factor $H$ of its Grassmannian pullback.  Black and white internal
vertices denote the two volume tensors.}
\label{bi-figure}
\end{figure}

\begin{lemma}\label{bi-diagram}
The left diagram in Figure~\ref{bi-figure} is a non-elliptic single biweb,
and its normalized invariant is $Z$.
\end{lemma}
\begin{proof}
The graph has $27$ internal trivalent vertices and $47$ edges, with boundary
degrees $(2,2,3,1,3,2)$ in the order $(a,x,b,y,c,z)$.
Its bounded faces away from the boundary are hexagons.  There is no digon
or loop and no internal four-cycle.  These assertions can be read directly
from the diagram; the complete rotation system is given in
Appendix~\ref{bi-certificate}.  At each of the six flags only one of its two
colors is used.  Hence the graph remains bipartite even at the boundary,
and has no boundary three-cycle.  It therefore meets the additional
non-ellipticity conditions for biwebs in \cite[Section~12]{FPsurface}.

Here is a finite contraction computation fixing the scalar and sign.
Set $a=e_1^*$, $b=e_2^*$, $c=e_3^*$.  Then
\begin{equation}\label{bi-slice}
 d=1,\qquad e=x_3z_2-x_2z_3,\qquad
 h=e y_1-x_3z_1y_2-x_1z_2y_3.
\end{equation}
Expand every internal volume tensor as $\varepsilon_{ijk}$ in the cyclic
order of the diagram.  A nonzero term assigns the three distinct indices
$1,2,3$ to the three edges at each internal vertex.  The edges ending at
$a,b,c$ are forced to have indices $1,2,3$, respectively.  The $12$ remaining
assignments, listed explicitly in Appendix~\ref{bi-certificate}, give
\begin{align*}
 [W]={}&x_1x_2y_3z_2z_3-x_1x_3y_3z_2^2+x_2^2y_1z_3^2\\
       &-2x_2x_3y_1z_2z_3+x_2x_3y_2z_1z_3
          +x_3^2y_1z_2^2-x_3^2y_2z_1z_2.
\end{align*}
This is $he$ by \eqref{bi-slice}.  This calculation includes the volume
signs: reflection reverses the cyclic order of each of the $27$ internal
vertices, changing the sign of the unreflected contraction.

To pass from this slice to arbitrary $a,b,c$, let $A$ have rows $a,b,c$ and
suppose $d\ne0$.  The matrix $G=\diag(1,1,d^{-1})A\in\SL_3$ sends the
three covectors to $e_1^*,e_2^*,d e_3^*$.  Both $[W]$ and $hde$ are
$\SL_3$-invariant and have the same multidegree
\[
 (\deg_a,\deg_b,\deg_c;\deg_x,\deg_y,\deg_z)=(2,3,3;2,1,2).
\]
Thus the slice identity proves $[W]=hde$ when $d\ne0$.  Polynomiality proves
it everywhere.
\end{proof}

\begin{lemma}\label{bi-tree}
The invariant $Z$ has a connected tree representation after splitting its
boundary clasps.
\end{lemma}
\begin{proof}
Take separate copies of every occurrence of a repeated subtree in
\begin{align}
 k&=c\times b,&
 A_R&=a\times(z\times k),& A_L&=(k\times x)\times a,\notag\\
 L&=b\times(x\times A_R),&
 R&=(A_L\times z)\times c.\label{bi-tree-formula}
\end{align}
We claim
\begin{equation}\label{bi-tree-identity}
 \det(R,L,y)=hde.
\end{equation}
On the slice of \eqref{bi-slice}, the successive cross products give
\[
 L=(-x_1z_2,0,-e),\qquad R=(-x_3z_1,-e,0).
\]
Expanding their determinant with $y$ gives
\[
 \det(R,L,y)=e^2y_1-e x_3z_1y_2-e x_1z_2y_3=eh.
\]
The same $\SL_3$ transformation and multidegree argument as in
Lemma~\ref{bi-diagram} proves \eqref{bi-tree-identity} without any
restriction on the inputs.

Every cross product in \eqref{bi-tree-formula} is a binary vertex.  The
outer determinant joins three disjoint argument trees at a new trivalent
vertex.  With the two occurrences of $k$ represented separately, the
result has eleven internal trivalent vertices and thirteen leaves.  It is
a connected tree before equal boundary labels are clasped.  Crossings are
allowed in a tensor diagram, so its leaf order imposes no further
restriction.  This is precisely a forest representation in the sense of
Conjecture~28.
\end{proof}

\subsection{The actual cluster map to nine vectors}
Let $w_1,\ldots,w_9\in V$ and put $P_{ijk}=\det(w_i,w_j,w_k)$ for increasing
indices.  The map of \cite[(25)--(27), Theorem~7.2]{Fraser} is
\begin{equation}\label{bi-map}
 \begin{split}
 F_{2j-1}&=(w_{3j-2},\ w_{3j-2}\times w_{3j-1}),\\
 F_{2j}&=(w_{3j},\ w_{3j-1}\times w_{3j}),\qquad 1\le j\le3.
 \end{split}
\end{equation}
The incidence relations hold because a cross product annihilates each of
its arguments.  On the consecutive-generic open sets, the pullback
$\Psi^*$ is a cluster quasi-isomorphism: it sends all variables of one
cluster to variables of one target cluster multiplied by frozen Laurent
monomials.  It also sends frozen variables to frozen monomials.  We use
this theorem with its coefficient factors, not as an ordinary ring
isomorphism.

For completeness the adjacent frozen pairings pull back as follows:
\begin{center}
\begin{tabular}{ccc}
\toprule
$i$ & $\Psi^*(\alpha_i(v_{i+1}))$ & $\Psi^*(\alpha_{i+1}(v_i))$\\
\midrule
$1$ & $P_{123}$ & $P_{123}$\\
$2$ & $P_{234}$ & $P_{345}$\\
$3$ & $P_{456}$ & $P_{456}$\\
$4$ & $P_{567}$ & $P_{678}$\\
$5$ & $P_{789}$ & $P_{789}$\\
$6$ & $P_{189}$ & $P_{129}$\\
\bottomrule
\end{tabular}
\end{center}
Here $i+1$ is read cyclically.  All entries are cyclic frozen Pl\"ucker
coordinates; no additional mutable denominator is concealed in this map.

Substitution into \eqref{bi-inputs} gives
\[
 a=w_1\times w_2,\quad x=w_3,\quad b=w_4\times w_5,
 \quad y=w_6,\quad c=w_7\times w_8,\quad z=w_9.
\]
Consequently
\begin{align}
 H:=\Psi^*h={}&P_{126}P_{459}P_{378}-P_{126}P_{345}P_{789}\notag\\
             &-P_{129}P_{456}P_{378}-P_{123}P_{459}P_{678},\label{bi-H}\\
 D:=\Psi^*d={}&P_{127}P_{458}-P_{128}P_{457},\label{bi-D}\\
 E:=\Psi^*e={}&P_{459}P_{378}-P_{345}P_{789},\qquad
 \Psi^*Z=HDE.\label{bi-E}
\end{align}

\subsection{A prime factor in the full polynomial ring}
The following argument is independent of any cluster algebra.

\begin{lemma}\label{bi-prime-h}
The polynomial $h$ is irreducible in the polynomial ring $P_0$ of the
eighteen coordinates of $a,b,c,x,y,z$.
\end{lemma}
\begin{proof}
Let $A$ again have rows $a,b,c$, and localize at $d=\det A$.  The coordinate
change $X=Ax$, $Y=Ay$, $Z'=Az$ identifies this localization with
\[
 \C[A_{ij},d^{-1}][X_1,X_2,X_3,Y_1,Y_2,Y_3,Z'_1,Z'_2,Z'_3].
\]
In these coordinates $h$ becomes
\[
 h_0=Y_1(X_3Z'_2-X_2Z'_3)-Y_2X_3Z'_1-Y_3X_1Z'_2.
\]
Over the UFD $\C[A_{ij},d^{-1},X_1,X_2,X_3,Z'_1,Z'_2,Z'_3]$, its three
$Y$-coefficients have greatest common divisor $1$: the monomials
$X_3Z'_1$ and $X_1Z'_2$ already have no common irreducible factor.  It is
therefore primitive and is irreducible by Gauss's lemma, since it is a
nonconstant linear polynomial over the fraction field.

The determinant $d$ is irreducible in $\C[A_{ij}]$.  For example, singular
$3\times3$ matrices form the closure of the image of
$\operatorname{Mat}_{3,2}\times\operatorname{Mat}_{2,3}\to
\operatorname{Mat}_{3,3}$, $(U,W)\mapsto UW$, so this hypersurface is
irreducible; its determinant has a nonzero derivative at
$\diag(1,1,0)$.  Hence a factor of $h$ that becomes a unit after inverting
$d$ must be a constant times a power of $d$.  But $d$ does not divide $h$:
at $a=b=c=e_1^*$ one has $d=0$ and $h=-2x_1y_1z_1\ne0$.  A factorization
of $h$ in $P_0$ is consequently trivial.
\end{proof}

\begin{lemma}\label{bi-pair-invariants}
Let $\SL_2$ act by right multiplication on the columns $u,v$ of a generic
$3\times2$ matrix.  The invariant ring is the polynomial ring in the three
coordinates of $u\times v$.  The same assertion holds with any additional
polynomial variables fixed by the action.
\end{lemma}
\begin{proof}
Put $p_{ij}=u_iv_j-u_jv_i$.  If $p_{12}\ne0$, the unique determinant-one
column operation making the first two rows $\diag(1,p_{12})$ gives
\[
 \begin{pmatrix}
 1&0\\0&p_{12}\\-p_{23}/p_{12}&p_{13}
 \end{pmatrix}.
\]
Indeed multiply the matrix on the right by
$B^{-1}\diag(1,p_{12})$, where $B$ is its top $2\times2$ block.  Its
determinant is $1$.  An invariant polynomial is thus a polynomial in the
three minors with $p_{12}$ inverted.  Using the rows $1,3$ gives the same
statement with $p_{13}$ inverted.  The three minors are algebraically
independent, as the displayed normal form realizes their generic values.
The intersection
\[
 \C[p_{12},p_{13},p_{23},p_{12}^{-1}]
 \cap\C[p_{12},p_{13},p_{23},p_{13}^{-1}]
   =\C[p_{12},p_{13},p_{23}]
\]
follows from unique factorization.  The reverse inclusion is immediate.
The argument is unchanged over a polynomial ring in fixed variables.
\end{proof}

\begin{lemma}\label{bi-factor-closure}
If a connected algebraic group $G$ with no nontrivial algebraic characters
acts on a polynomial ring $P$, each irreducible factor in $P$ of a nonzero
$G$-invariant polynomial is itself $G$-invariant.
\end{lemma}
\begin{proof}
Unique factorization lets $G$ permute the finitely many associate classes
of factors.  Connectedness makes this permutation constant.  Thus
$gq=\chi(g)q$ for each irreducible factor $q$ and a scalar $\chi(g)$.
Comparing a nonzero coefficient of $q$ shows that $\chi$ is a regular
character.  It is therefore trivial.
\end{proof}

\begin{proposition}\label{bi-prime-H}
$H$ is prime in $P=\C[w_{ri}:1\le r\le3,\ 1\le i\le9]$.
\end{proposition}
\begin{proof}
Let $G=(\SL_2)^3$ mix the column pairs $(1,2)$, $(4,5)$, $(7,8)$,
respectively, and fix columns $3,6,9$.  Applying
Lemma~\ref{bi-pair-invariants} three times identifies $P^G$ with $P_0$
under
\[
 (a,b,c,x,y,z)=(w_1\times w_2,w_4\times w_5,w_7\times w_8,w_3,w_6,w_9).
\]
The generators are independent by the same normal forms.  Hence $H$ is
irreducible in $P^G$ by Lemma~\ref{bi-prime-h}.  Each $\SL_2$ is connected
and has no nontrivial characters: it is generated by its two unipotent
one-parameter subgroups, and an algebraic homomorphism from the additive
group to $\C^*$ is trivial.  Lemma~\ref{bi-factor-closure} implies that
any factorization of $H$ in $P$ would be a factorization in $P^G$.
Thus $H$ is irreducible, and is prime because $P$ is a polynomial UFD.
\end{proof}

\subsection{Excluding every frozen Laurent multiple}
The right diagram in Figure~\ref{bi-figure} is the alternating six-cycle
with its three covector leaves replaced by the forks $(1,2)$, $(4,5)$,
$(7,8)$.  Its polynomial is $H$, up to the fixed volume sign.  One direct
verification before the forks are inserted is
\[
 h=\tr\bigl(C(a)C(x)C(b)C(y)C(c)C(z)\bigr),\qquad
 C(u)w=u\times w,
\]
using coordinate identifications to compose the alternating maps.
The identity $C(u)C(v)=vu^t-(u^tv)I$ gives exactly the four terms of
\eqref{bi-h}.  Inserting the three ordered forks gives \eqref{bi-H}.

This is a non-elliptic single web with an internal cycle, and no
arborization move can start.  In the planar situation an initial arborizing
move requires a boundary four-cycle; see \cite[Example~9.7]{Fraser} or
\cite[Definitions~10.2--10.3]{FPdisk}.  All nine boundary vertices here are
univalent.  Equivalently, its only nontrivial rooted tree branches are the
three forks, with different leaf sets, so none is a matching sibling pair.
The web is therefore not arborizable.

Let $R_9=P^{\SL_3}$, the coordinate ring of the affine Grassmannian cone
for $\Gr(3,9)$.  Scott's theorem identifies its ordinary coordinate-ring
cluster algebra with $R_9$ \cite[Theorem~3]{Scott}.  The frozen variables
are the cyclic three-column minors.  Fraser's theorem states that every
mutable variable is an indecomposable arborizable web invariant
\cite[Theorem~9.10(1)]{Fraser}.  The linear independence of the normalized
web basis \cite{Kuperberg} implies that no mutable variable is a nonzero
constant multiple of $H$.  Nor is $H$ a frozen variable: it has total
coordinate degree $9$, whereas a frozen minor has degree $3$.

Suppose now that
\begin{equation}\label{bi-impossible}
 HDE=M_f\prod_j X_j^{n_j},\qquad n_j\ge0,
\end{equation}
where $M_f$ is a frozen Laurent monomial and the $X_j$ are mutable cluster
variables.  We do not even need them to lie in one cluster.  Clear the
frozen denominators in \eqref{bi-impossible}.  By
Proposition~\ref{bi-prime-H}, $H$ divides the polynomial on the right in
the full coordinate ring $P$.  Its degree excludes divisibility of any
frozen minor, so $H$ divides some $X_j$.  Write $X_j=HQ$ with $Q\in P$.
Invariance gives $H(gQ-Q)=0$ for every $g\in\SL_3$, whence $Q\in R_9$.

Mutable variables are irreducible in the ordinary cluster algebra with
noninverted coefficients \cite[Theorem~3.1, with $p=n$]{GLS}.  Thus the
factorization $X_j=HQ$ in $R_9$ forces $Q$ to be a unit.  A unit of
$R_9\subset P$ is a nonzero constant, so $X_j$ is a nonzero constant
multiple of $H$, a contradiction.  Notice that this argument needs no
factoriality assertion about $R_9$ and no assertion that an arbitrary
cluster variable is irreducible in $P$.

Finally, if $Z$ were a six-flag cluster monomial, the quasi-isomorphism
\eqref{bi-map} would give \eqref{bi-impossible}.  The same conclusion holds
if $Z$ is multiplied or divided by a frozen monomial, since the frozen
pullbacks are the minors listed above.  This is impossible.  Lemmas
\ref{bi-diagram} and~\ref{bi-tree} now prove Theorem~\ref{main-forest}.
\appendix
\section{The finite biweb contraction}\label{bi-certificate}

This appendix specifies the left diagram of Figure~\ref{bi-figure} without
depending on drawing resolution.  Number its boundary vertices
\[
 0=x,\quad1=a,\quad2=z,\quad3=b,\quad4=c,\quad5=y.
\]
The boundary order is $(1,0,3,5,4,2)$.  Internal black vertices are
\[
 6,7,9,10,11,12,13,14,15,24,25,28,29,31;
\]
the other internal vertices are white.  The following triples give the
cyclic order used by each volume tensor.  They also determine every edge.
Boundary adjacency lists are
\[
 0:(22,23),\ 1:(6,7),\ 2:(20,21),\
 3:(10,11,12),\ 4:(13,14,15),\ 5:(32).
\]
\begin{longtable}{rlll}
\toprule
$v$ & cyclic neighbors & $v$ & cyclic neighbors\\\midrule\endhead
6 & $(22,8,1)$ & 20 & $(25,2,7)$\\
7 & $(8,20,1)$ & 21 & $(15,2,25)$\\
8 & $(9,7,6)$ & 22 & $(0,24,6)$\\
9 & $(27,26,8)$ & 23 & $(12,24,0)$\\
10 & $(32,16,3)$ & 24 & $(23,27,22)$\\
11 & $(3,16,17)$ & 25 & $(26,21,20)$\\
12 & $(3,17,23)$ & 26 & $(29,25,9)$\\
13 & $(32,4,18)$ & 27 & $(28,9,24)$\\
14 & $(18,4,19)$ & 28 & $(17,30,27)$\\
15 & $(4,21,19)$ & 29 & $(30,19,26)$\\
16 & $(11,10,31)$ & 30 & $(31,29,28)$\\
17 & $(12,11,28)$ & 31 & $(18,30,16)$\\
18 & $(31,13,14)$ & 32 & $(5,13,10)$\\
19 & $(14,15,29)$ &  & \\
\bottomrule
\end{longtable}

For the contraction, edges are ordered lexicographically by their two
endpoint numbers:
\[
\begin{gathered}
(0,22),\ (0,23),\ (1,6),\ (1,7),\ (2,20),\ (2,21),\ (3,10),\ (3,11)\\
(3,12),\ (4,13),\ (4,14),\ (4,15),\ (5,32),\ (6,8),\ (6,22),\ (7,8)\\
(7,20),\ (8,9),\ (9,26),\ (9,27),\ (10,16),\ (10,32),\ (11,16),\ (11,17)\\
(12,17),\ (12,23),\ (13,18),\ (13,32),\ (14,18),\ (14,19),\ (15,19),\ (15,21)\\
(16,31),\ (17,28),\ (18,31),\ (19,29),\ (20,25),\ (21,25),\ (22,24),\ (23,24)\\
(24,27),\ (25,26),\ (26,29),\ (27,28),\ (28,30),\ (29,30),\ (30,31)
\end{gathered}
\]
At $a=e_1^*,b=e_2^*,c=e_3^*$, each incident edge at boundary vertices
$1,3,4$ is forced to have color $1,2,3$, respectively.  Requiring the three
colors at each internal vertex to be distinct leaves the following $12$
colorings.  A color word has one digit per edge in the displayed order.
Its sign is the product of the $27$ alternating-tensor signs in the cyclic
orders above.
\begin{center}\small
\begin{tabular}{@{}cl@{}}
\toprule
sign & edge colors (in lexicographic edge order)\\\midrule
- & \texttt{12113222233332332132311313122121223313213211321}\\
- & \texttt{23111322233322332132133131211212223331123211321}\\
+ & \texttt{22113322233312332123133131122121223312132311321}\\
+ & \texttt{21113222233332332132311313122121223313123211321}\\
+ & \texttt{23113122233322332132133131211212223313123211321}\\
- & \texttt{23113222233312332132133131122121223313123211321}\\
+ & \texttt{12112322233333223123311313122121223312312311321}\\
+ & \texttt{32111322233323223123133131211212223321132311321}\\
- & \texttt{32112322233313223123133131122121223312132311321}\\
- & \texttt{31112222233333223132311313122121223313123211321}\\
- & \texttt{33112122233323223132133131211212223313123211321}\\
+ & \texttt{33112222233313223132133131122121223313123211321}\\
\bottomrule
\end{tabular}\end{center}

At boundary vertices $0,5,2$, multiply the coordinates of $x,y,z$
indicated by the incident edge colors.  Grouping the twelve terms gives:
\begin{center}
\begin{tabular}{lrrr}
\toprule
monomial & positive terms & negative terms & coefficient\\
\midrule
$x_1x_2y_3z_2z_3$ & $2$ & $1$ & $1$\\
$x_1x_3y_3z_2^2$ & $0$ & $1$ & $-1$\\
$x_2^2y_1z_3^2$ & $1$ & $0$ & $1$\\
$x_2x_3y_1z_2z_3$ & $0$ & $2$ & $-2$\\
$x_2x_3y_2z_1z_3$ & $2$ & $1$ & $1$\\
$x_3^2y_1z_2^2$ & $1$ & $0$ & $1$\\
$x_3^2y_2z_1z_2$ & $0$ & $1$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
This is exactly the slice polynomial in the proof of
Lemma~\ref{bi-diagram}.  Exhaustiveness can also be checked without
polynomial expansion: start with the eight forced boundary half-edges,
and at a vertex with two known colors force the third; whenever only one
color is known, choose the order of the two remaining colors.  Discard a
choice immediately if it repeats a color at a neighboring vertex.  The
rotation and edge tables make this a finite three-color calculation.

\end{document}